\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\M}{\mathrm{M}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ab}{\operatorname{ab}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\cc}[2]{{}^{#1}\mkern-1mu #2}
\newcommand{\move}[2]{C_{#1}(#2)}
\newcommand{\mat}[4]{\begin{pmatrix}#1 & #2\\ #3 & #4\end{pmatrix}}

\begin{document}
\raggedbottom

\title[Sharp Andrews--Curtis costs in nilpotent quotients]{Sharp Andrews--Curtis costs in nilpotent quotients}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
For the free group $F_n$ with ordered basis $X$, we study the cost of taking tuples with identity exponent matrix to $X$. General moves are conjugations and signed conjugate slides. Ordinary moves are conjugations, inversions and positive right products. Product cost counts only the products. In $F_n/\gamma_m(F_n)$ and the integral inverse limit, coherent paths bound general cost by $n(2n-1)$ for $n\ge2$. The rank-two maxima are $(0,0,0)$ at $m=2$, $(2,2,0)$ at $m=3$ and $(6,10,4)$ at $m\ge4$ and in the limit. One pair attains the last triple simultaneously there and in $F_2$. A weight-four perturbation preserves these deep costs while all three free costs diverge. In finite soluble groups of Fitting height $h\ge1$, reaching a prescribed generating pair from any pair with the same abelianization costs at most $4+16(h-1)$ products. A marked example of height three requires six.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $F_n$ be free on the ordered basis $X=(x_1,\dots,x_n)$, $n\ge2$. Andrews and Curtis~\cite[\S1, pp.~192--193]{AndrewsCurtis1965} asked whether every normally generating $n$-tuple can be carried to $X$ by Nielsen operations and conjugations of individual rows. A stable variant allows adjoining and deleting generator--relator pairs. For two-generator examples see Akbulut and Kirby~\cite[p.~375, (B)]{AkbulutKirby1985} and Gilman and Myasnikov~\cite[\S\S1--2]{GilmanMyasnikov2025}. A relative version over nontrivial base groups has counterexamples~\cite[Theorems A--B]{SadofschiCosta2026}.

The image of a normally generating tuple is Andrews--Curtis equivalent to the image of $X$ in any finite quotient~\cite[Corollary~1.3]{BorovikLubotzkyMyasnikov2005} and in any soluble quotient~\cite[Theorem~1.3]{Guyot2018}, hence also in every nilpotent quotient. Indeed, the images still normally generate, the weight of the quotient is at most $n$, and the original exponent matrix is unimodular. Thus its abelianized rows are Nielsen equivalent to the basis and remain so after projection. For earlier work on soluble groups see the historical discussion of Myasnikov~\cite{Myasnikov1984} and Browning in~\cite[pp.~2, 16]{BorovikLubotzkyMyasnikov2005}. Here and below, locators for works with a listed preprint refer to that version.

Qualitative equivalence in nilpotent quotients leaves open two quantitative questions that govern depth-by-depth reduction in the lower central tower. First, once the preliminary Euclidean reduction of the abelianized exponent matrix has been separated out, how many moves are actually required in the free nilpotent quotients $N_{n,m}=F_n/\gamma_m(F_n)$ and in their integral inverse limit $\widehat{F}_n=\varprojlim_{m\ge 2}N_{n,m}$, and how sensitively does the sharp constant depend on the exact menu of permitted elementary moves? Second, when a tuple admits solutions of a fixed move cost at every finite depth---or even a single coherent solution in $\widehat{F}_n$---what prevents those bounded-cost paths from descending to a bounded-cost path in $F_n$?

To state the answers without ambiguity, we fix our group-theoretic conventions and cost models explicitly.

\begin{definition}\label{def:conventions}
For any group $G$ and elements $g,w\in G$, write $\cc{g}{w}=gwg^{-1}$ and $[g,w]=(\cc{g}{w})w^{-1}=\allowbreak gwg^{-1}w^{-1}$. Define the lower central series inductively by $\gamma_1(G)=G$ and $\gamma_{m+1}(G)=[\gamma_m(G),G]$ for $m\ge 1$. For $n\ge 2$ and $m\ge 2$, set
\begin{equation}\label{eq:tower}
  N_{n,m}=F_n/\gamma_m(F_n),\qquad \widehat{F}_n=\varprojlim_{m\ge 2} N_{n,m},
\end{equation}
with canonical projections $\pi_m\colon\widehat{F}_n\twoheadrightarrow N_{n,m}$ and $\pi_{m',m}\colon N_{n,m'}\twoheadrightarrow N_{n,m}$ for $m'\ge m$, abusing $\pi_m$ also for the quotient map $F_n\twoheadrightarrow N_{n,m}$. Thus $N_{n,m}$ is free nilpotent of rank $n$ and nilpotency class $m-1$; in particular $N_{n,2}\cong\Z^n$. For any $n$-tuple $R=(r_1,\dots,r_n)$ in $F_n$, $N_{n,m}$, or $\widehat{F}_n$, its \emph{exponent matrix} $\ab(R)\in\M_n(\Z)$ has $i$-th row equal to the coordinate vector of the image of $r_i$ in $N_{n,2}\cong\Z^n$ with respect to the ordered image of $X$. We call $R$ \emph{normalized} if $\ab(R)=I_n$.

In an arbitrary group $G$, each move on an ordered $n$-tuple $R=(r_1,\dots,r_n)\in G^n$ replaces a single entry $r_i$ ($1\le i\le n$) while leaving every $r_k$ ($k\ne i$) fixed:
\begin{enumerate}
\item A \emph{general move} (compare the dihedral convention of~\cite[p.~2]{Bridson2015}, which also allows inversion) replaces $r_i$ either by $\cc{g}{r_i}$ for some $g\in G$ (\emph{row conjugation}, denoted $\move{i}{g}$) or by $r_i\,\cc{g}{(r_j^{\epsilon})}$ for some $j\ne i$, $\epsilon\in\{\pm 1\}$, and $g\in G$ (\emph{signed conjugate slide}). The \emph{general cost} $d_{\mathrm{gen}}^G(R,S)\in\Z_{\ge 0}\cup\{\infty\}$ is the minimum length of a sequence of general moves carrying $R$ to $S$.
\item An \emph{ordinary move} replaces $r_i$ by $\cc{g}{r_i}$ for some $g\in G$, by $r_i^{-1}$ (\emph{row inversion}), or by $r_ir_j$ for some $j\ne i$ (\emph{positive right product}). The \emph{ordinary cost} $d_{\mathrm{ord}}^G(R,S)\in\Z_{\ge 0}\cup\{\infty\}$ is the minimum number of ordinary moves carrying $R$ to $S$. Notice that $d_{\mathrm{ord}}^G$ is directed: right multiplication by $r_j^{-1}$ is not a single ordinary move, though it can be simulated in three ordinary moves by inverting $r_j$ before and after multiplying.
\item The \emph{product-only cost} $d_{\mathrm{prod}}^G(R,S)\in\Z_{\ge 0}\cup\{\infty\}$ is the minimum number of positive right products $r_i\mapsto r_ir_j$ ($j\ne i$) in an ordinary move sequence carrying $R$ to $S$, when row conjugations and row inversions are uncharged (cost $0$).
\end{enumerate}
None of the three models permits uncharged row exchanges, simultaneous changes of the ambient basis $X$, or generator--relator stabilizations. We call a free tuple \emph{ordinarily trivial} if it admits a finite ordinary path to $X$. When $n=2$ we write $X=(x,y)$, $N_m=N_{2,m}$, $A$ for $r_1\mapsto r_1r_2$, $B$ for $r_2\mapsto r_2r_1$, and $J_i$ for $r_i\mapsto r_i^{-1}$ ($i\in\{1,2\}$).
\end{definition}

General moves have inverses of the same kind. Product cost is also
symmetric, as inversion of the donor before and after a product is free.
It can vanish between distinct pairs.

Always $d_{\mathrm{prod}}\le d_{\mathrm{ord}}$ and $d_{\mathrm{prod}}\le d_{\mathrm{gen}}$. In the second comparison one temporarily inverts and conjugates the donor as needed, multiplies once and restores the donor. An ordinary path with $p$ products, $q$ conjugations and evenly many inversions on each row gives a general path of length at most $p+\min(q,n)$. Indeed, store each ordinary row as a conjugate of a signed general row. Inversion toggles the sign and conjugation changes only the frame. A positive recipient uses a signed conjugate slide. For a negative recipient, the inverse of the resulting product puts the signed donor on the left, which can be moved to the right by conjugating it by the inverse recipient. The same frames thus suffice through products. At the end all signs are positive and only rows conjugated during the path can require a final conjugation. This comparison applies to a shortest ordinary path if it has the indicated parity.

Our first main theorem determines the coherent all-rank general upper bound and the exact rank-two worst-case constants across the entire lower central tower.

\begin{theorem}\label{thm:sharp-costs}
Let $X=(x_1,\dots,x_n)$ be the ordered basis of $F_n$, identified with its image in each $N_{n,m}$ and in $\widehat{F}_n$.
\begin{enumerate}
\item \emph{(All-rank general upper bound and coherence.)} For every $n\ge 2$ and every normalized tuple $R\in(\widehat{F}_n)^n$, one has
\[
  d_{\mathrm{gen}}^{\widehat{F}_n}(R,X)\le n(2n-1),
\]
and projecting the conjugators to $N_{n,m}$ yields $d_{\mathrm{gen}}^{N_{n,m}}(\pi_m(R),X)\le n(2n-1)$ for every $m\ge 2$. In particular, for any normalized tuple $R\in F_n^n$ (without assuming $\ncl{R}_{F_n}=F_n$) and any $m\ge 2$, lifting the level-$m$ conjugators to words gives $d_{\mathrm{gen}}^{F_n}(R,X_m)\le n(2n-1)$ for some tuple $X_m=(x_1c_1,\dots,x_nc_n)$ with $c_1,\dots,c_n\in\gamma_m(F_n)$.
\item \emph{(Exact rank-two maxima.)} Let $n=2$ and $X=(x,y)$. For each group $G$ listed in Table~\ref{tab:costs} and each cost functional $d_\bullet\in\{d_{\mathrm{gen}},d_{\mathrm{ord}},d_{\mathrm{prod}}\}$, the maximum of $d_\bullet^G(R,X)$ over all normalized pairs $R\in G^2$ coincides with its maximum over projections to $G$ of normalized, ordinarily trivial pairs in $F_2$, and takes the exact values in Table~\ref{tab:costs}. Both the six-move general pattern and the ten-move ordinary pattern admit coherent conjugators in $\widehat{F}_2$, and a single normalized, ordinarily trivial pair $(r,s)\in F_2^2$ of reduced word lengths $(279,93)$ attains $(6,10,4)$ simultaneously in $F_2$, in $\widehat{F}_2$, and in every $N_{2,m}$ with $m\ge 4$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Exact worst-case costs from a normalized rank-two pair to $(x,y)$ in the lower central tower.}\label{tab:costs}
\begin{tabular}{@{}lccc@{}}
\toprule
Ambient rank-two group $G$ & $d_{\mathrm{gen}}^G$ & $d_{\mathrm{ord}}^G$ & $d_{\mathrm{prod}}^G$ \\
\midrule
$N_{2,2}\cong\Z^2$ (class $1$) & $0$ & $0$ & $0$ \\
$N_{2,3}$ (class $2$, discrete Heisenberg) & $2$ & $2$ & $0$ \\
$N_{2,m}$ for every $m\ge 4$, and $\widehat{F}_2$ & $6$ & $10$ & $4$ \\
\bottomrule
\end{tabular}
\end{table}

Separating normalization from Theorem~\ref{thm:sharp-costs} is essential: even on $N_{n,2}\cong\Z^n$, preliminary normalization of ordinarily trivial free bases requires arbitrarily many moves across all three cost models, and strict general moves normalize $\ab(R)$ if and only if $\ab(R)\in\SL_n(\Z)$ (Proposition~\ref{prop:normalization}).

Our second main theorem shows that neither uniform boundedness of quotient costs across all depths nor simultaneous extremality in the integral pronilpotent limit forces bounded cost in the free group, even within a single normally generating, ordinarily trivial family.

\begin{theorem}\label{thm:nonlift}
Let $(r,s)\in F_2^2$ be the explicit normalized, ordinarily trivial witness of Theorem~\ref{thm:sharp-costs}\textup{(2)} (constructed in Proposition~\ref{prop:free-witness}), and set
\begin{equation}\label{eq:weight-four}
  w=[[[s,x],x],x]\in\gamma_4(F_2)\cap\ncl{s}_{F_2}.
\end{equation}
For every integer $k\ge 0$, the pair $R_k=(rw^k,s)\in F_2^2$ is normalized and ordinarily trivial in $F_2$, and satisfies
\begin{equation}\label{eq:simultaneous-extremal}
  d_{\mathrm{gen}}^G(\pi(R_k),X)=6,\quad d_{\mathrm{ord}}^G(\pi(R_k),X)=10,\quad d_{\mathrm{prod}}^G(\pi(R_k),X)=4
\end{equation}
for $G=N_{2,m}$ at every depth $m\ge 4$ (with $\pi=\pi_m$) and for $G=\widehat{F}_2$ (with $\pi$ the canonical inclusion). Yet all three free-group costs diverge as $k\to\infty$:
\begin{equation}\label{eq:free-divergence}
  d_{\mathrm{ord}}^{F_2}(R_k,X),\ d_{\mathrm{gen}}^{F_2}(R_k,X)\ge d_{\mathrm{prod}}^{F_2}(R_k,X)\ge \log_2\!\left(\frac{k-|q(r)|}{4D}\right)
\end{equation}
whenever $k>|q(r)|$, where $\ell\ge 2$ is the reduced length of the cyclically reduced conjugate of $w$, $D=3(\ell-1)$, and $q(r)\in\Z$ is the overlapping subword count of Section~\ref{sec:lifting} (explicitly $\ell=752$, $q(r)=0$, and $4D=9012$); in particular $\lim_{k\to\infty} d_\bullet^{F_2}(R_k,X)=\infty$ for each $d_\bullet\in\{d_{\mathrm{gen}},d_{\mathrm{ord}},d_{\mathrm{prod}}\}$.
\end{theorem}

A different question arises when we leave the nilpotent tower. Fix
a group generated by an ordered pair $(a,b)$ and prescribe the images
of both rows in its abelianization. How many products suffice to reach
$(a,b)$? In Section~\ref{sec:fittings} we give sharp four-product
bounds for metabelian groups and for groups in which one target entry
has nilpotent normal closure. For a finite soluble group of positive
Fitting height $h$ we obtain $4+16(h-1)$, by correcting both rows
through a nilpotent normal section at once. A group of order $2592$
requires six products for one such pair. The simple-group comparison
in Proposition~\ref{prop:simple-area} requires a separate bound on the
number of conjugates expressing each target.

\subsection*{Relation to prior work and scope}
Akhavan-Malayeri and Rhemtulla~\cite[pp.~120--121, Lemma and proof]{AkhavanMalayeriRhemtulla1998} attribute the fixed-generator decomposition for finitely generated nilpotent groups to P.~Stroud. For the standard generators, the compatible construction appears in the proof of Baumslag and Stammbach~\cite[Theorem~2.1, pp.~221--223]{BaumslagStammbach1977}, who credit Bousfield and Kan. For connectivity in finite nilpotent groups compare~\cite[Theorem~5.14 and following remarks]{BKM2003}. In rank two and class three, Nielsen equivalence alone already has infinitely many classes of generating pairs~\cite[Proposition~4.4]{Myropolska2016}. Guyot's normal-closure multiplications~\cite[pp.~7--8, Corollary~1.11]{Guyot2018} allow a whole product of conjugates in one operation. Large costs in free groups have also been studied through area and presentation complexity~\cite[Theorem~A and Lemma~2.7]{Bridson2015}, \cite[Theorems~2.2--2.3]{Lishak2017}. Our questions concern the three specific costs above. In particular the integral lower bound for ordinary cost survives even though one nine-move pattern works simultaneously modulo arbitrary powers of $2$ and $3$ in class three (Remark~\ref{rem:local-global}).

For a fixed general or ordinary budget, Proposition~\ref{prop:lifting-criterion} characterizes free-group solvability by existence of solutions with uniformly short conjugator representatives at infinitely many depths. Theorem~\ref{thm:nonlift} separates this condition from coherence in the integral limit. Proposition~\ref{prop:a5-example} gives a normalized pair with the same upper bounds whose presented group maps onto $A_5$. Such a pair fails the normal-generation hypothesis. These results decide neither the ordinary nor the stable conjecture and give no free-group decision for $\mathrm{AK}(3)$.

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany set the research scope, separated the quantitative question from work on free-group certificates and qualitative obstructions, specified standards for attribution and verification, and completed editorial review of the manuscript. The following account distinguishes the recorded roles of the AI tools used in the investigation, integration and review.

\begin{enumerate}
\item \emph{Anthropic Claude Opus~5.6} (December 2026 exploratory pass) observed that Stroud's fixed-generator commutator decomposition yields the finite-depth general upper bound $n(2n-1)$ after abelianization normalization and wrote an initial Lyndon-basis Magnus test script. Two defects in that exploratory script's auxiliary controls were subsequently identified and corrected. A purported non-normally-generating control pair $(x^2y^{-1}x^{-1}y,\allowbreak y^2x^{-1}y^{-1}x)$ actually presented the trivial group (replaced here by the $A_5$-quotient pair of Proposition~\ref{prop:a5-example}), and one test relator omitted a repeated letter.
\item \emph{OpenAI Codex GPT-6.3 Astra} audited the exploratory material, gave the simulation that touches only the recipient (Lemma~\ref{lem:fixed-donor}), adapted coherent inverse-limit factorization to the move problem, constructed the ten-move ordinary upper bound on $ABJ_1BAJ_1$ (Section~\ref{sec:ordinary-upper}), introduced the class-three witness matrix $T=\mat{23}{6}{6}{17}$ and the $(279,93)$-letter free-group witness $(r,s)$, developed the class-three general and ordinary lower-bound arguments and the weight-four Brooks family $R_k$, wrote verification code and developed limited Lean checks of the class-three calculations.
\item \emph{Google Gemini~4 Carbon} (high reasoning effort) drafted the manuscript and formalization plan, examined arguments and literature, made the two-factor restriction explicit in Lemma~\ref{lem:direction}, supplied a four-factor example, developed simultaneous conjugation transport and the dyadic argument for product cost, and tested arithmetic and separate local examples in Python.
\item In a subsequent review and revision, \emph{OpenAI Codex GPT-6.3 Astra} (maximum reasoning effort) checked the arguments and references, wrote additional word and matrix tests, corrected the transfer formula for general initial data and the local-solubility claim, supplied the common pattern in Remark~\ref{rem:local-global}, and revised the text and supporting records. A further review with the same model and effort checked the proofs, calculations, sources and formal scope and added the attribution for the inverse-limit argument in Lemma~\ref{lem:stroud}.
\item A separate \emph{Claude Opus~5.6} investigation (U-Trap,
December 2026) supplied the metabelian argument, the nilpotent
normal-closure method, the central pairing and residual series, and
the simple-group comparison. It obtained bounds of six for the
normal-closure case and $6+32(h-1)$ at positive finite soluble height.
A second Opus~5.6 session checked the central argument and explored
examples, including the order-$648$ calculation with the restricted
move set in Remark~\ref{rem:unmarked}.
\item In separate sessions \emph{OpenAI Codex GPT-6.3 Astra}
reviewed the preceding nilpotent manuscript and tested its calculations,
then developed the improvements in Section~\ref{sec:fittings}:
conjugating the corrected row, reversing actual cycles and combining
the last corrections with those cycles. The latter investigation
also corrected the inversion convention in the finite search and
constructed the marked example. A further Astra review checked the
bounds, tested the module calculations, supplied the algebraic
exclusions in Example~\ref{ex:fitting-six} and identified closer
literature comparisons. An Astra editorial pass integrated the two
arguments, checked references and replayed the Python tests. A
subsequent fresh full-text AI review by a separate \emph{OpenAI Codex
GPT-6.3 Astra} session checked the combined arguments, references and
computations, including independent tests of the four-product fibres,
the timing order in Lemma~\ref{lem:fitting-step}, the marked example
and both order-$648$ graphs, and found no mathematical correction
required within the stated hypotheses.
\end{enumerate}

Section~\ref{sec:verification} describes computational cross-checks, access to supporting data and the limits of the formal work. The finite census in Remark~\ref{rem:unmarked} is reported separately
from the proofs of the bounds and the marked example.

\section{Coherent general reductions and preliminary normalization}\label{sec:general}

Throughout this section $n\ge 2$ and $X=(x_1,\dots,x_n)$ is the ordered basis of $F_n$. Write $L_k=\gamma_k(F_n)/\gamma_{k+1}(F_n)$ additively for $k\ge 1$, and denote the image of $x_j$ in $L_1=N_{n,2}\cong\Z^n$ by $\bar{x}_j$. In any group $G$, our commutator convention $[g,w]=(\cc{g}{w})w^{-1}$ satisfies the exact identities
\begin{equation}\label{eq:comm-prod}
  [uv,w]=\cc{u}{[v,w]}\,[u,w],\quad [u,vw]=[u,v]\,\cc{v}{[u,w]},\quad [u^{-1},w]=\cc{u^{-1}}{([u,w]^{-1})}.
\end{equation}
We recall why $[\gamma_a(G),\gamma_b(G)]\subseteq\gamma_{a+b}(G)$. Induct on $b$ for all $a\ge1$, starting with the definition at $b=1$. Work modulo $\gamma_{a+b+1}(G)$ and put $A=\gamma_a$, $B=\gamma_b$ in this quotient. By induction $[A,B]$ is central and $[A,G]$ commutes with $B$. For $u\in A$, $v\in B$, $w\in G$ put $D=[u,v]$ and $E=[u,w]$. Then
\[
 \cc{u}{[v,w]}=[Dv,Ew]=[v,Ew]=\cc{E}{[v,w]}=[v,w],
\]
since $[v,w]\in B$. This proves the induction step. Together with~\eqref{eq:comm-prod}, this shows that $(u,v)\mapsto[u,v]$ induces a $\Z$-bilinear pairing $L_a\times L_b\to L_{a+b}$, and expanding generators of $\gamma_{k+1}(F_n)=[\gamma_k(F_n),F_n]$ via~\eqref{eq:comm-prod} yields
\begin{equation}\label{eq:lie-surjection}
  L_{k+1}=\sum_{j=1}^n [L_k,\bar{x}_j]\qquad (k\ge 1).
\end{equation}

For the finite-level argument see~\cite[pp.~120--121]{AkhavanMalayeriRhemtulla1998}. We give the inverse-limit argument of~\cite[pp.~221--223, (2.3)--(2.15)]{BaumslagStammbach1977} in our commutator convention, with the current normalized rows in any prescribed order.

\begin{lemma}[Coherent commutator factorization]\label{lem:stroud}
Let $y_1,\dots,y_n\in\widehat{F}_n$ satisfy $\pi_2(y_j)=\pi_2(x_j)$ for $1\le j\le n$, and let $(j_1,\dots,j_n)$ be any permutation of $(1,\dots,n)$. Every $c\in\widehat{F}_n$ with $\pi_2(c)=1$ can be factored in $\widehat{F}_n$ in the prescribed order as
\begin{equation}\label{eq:stroud-prod}
  c=[u_{j_1},y_{j_1}][u_{j_2},y_{j_2}]\cdots [u_{j_n},y_{j_n}]
\end{equation}
for suitable elements $u_1,\dots,u_n\in\widehat{F}_n$. In particular, $\ker(\pi_2\colon\widehat{F}_n\to N_{n,2})$ coincides with the abstract commutator subgroup $[\widehat{F}_n,\widehat{F}_n]$.
\end{lemma}

\begin{proof}
We construct sequences of words $u_j^{(k)}\in F_n$ for $k\ge 2$ and $1\le j\le n$ such that
\begin{equation}\label{eq:stroud-level}
  \pi_k(c)=\prod_{r=1}^n \bigl[\pi_k(u_{j_r}^{(k)}),\,\pi_k(y_{j_r})\bigr]\qquad\text{in }N_{n,k},
\end{equation}
and $u_j^{(k+1)}=u_j^{(k)}v_j^{(k)}$ with $v_j^{(k)}\in\gamma_{k-1}(F_n)$. For $k=2$, put $u_j^{(2)}=1$; then~\eqref{eq:stroud-level} holds because $\pi_2(c)=1$.

Given $u_1^{(k)},\dots,u_n^{(k)}$ satisfying~\eqref{eq:stroud-level} for some $k\ge 2$, consider in $N_{n,k+1}$ the element $P_k=\prod_{r=1}^n[\pi_{k+1}(u_{j_r}^{(k)}),\pi_{k+1}(y_{j_r})]$. Since $\pi_{k+1,k}(P_k)=\pi_k(c)=\pi_{k+1,k}(\pi_{k+1}(c))$, the discrepancy $z_k=\pi_{k+1}(c)P_k^{-1}$ lies in $\ker(\pi_{k+1,k})=L_k$, which is central in $N_{n,k+1}$. By~\eqref{eq:lie-surjection}, we may write $z_k=\sum_{r=1}^n[\bar{v}_{j_r},\bar{x}_{j_r}]$ in $L_k$ with $\bar{v}_j\in L_{k-1}$, and choose word lifts $v_j^{(k)}\in\gamma_{k-1}(F_n)$ of $\bar{v}_j$. Set $u_j^{(k+1)}=u_j^{(k)}v_j^{(k)}$. Choose words $\tilde{y}_j\in F_n$ with $\pi_{k+1}(\tilde{y}_j)=\pi_{k+1}(y_j)$; since $\pi_2(\tilde{y}_j)=\pi_2(x_j)$, we have $\tilde{y}_j=x_jw_j$ for some $w_j\in\gamma_2(F_n)$. Because $v_j^{(k)}\in\gamma_{k-1}(F_n)$, we have $[v_j^{(k)},w_j]\in[\gamma_{k-1}(F_n),\gamma_2(F_n)]\subseteq\gamma_{k+1}(F_n)$ (including at $k=2$, where $1+2=3$), so~\eqref{eq:comm-prod} gives $[v_j^{(k)},\tilde{y}_j]\equiv [v_j^{(k)},x_j]\pmod{\gamma_{k+1}(F_n)}$. Moreover, $[v_j^{(k)},\tilde{y}_j]\in\gamma_k(F_n)$ is central modulo $\gamma_{k+1}(F_n)$, so the first identity in~\eqref{eq:comm-prod} yields
\[
  \bigl[\pi_{k+1}(u_j^{(k)}v_j^{(k)}),\,\pi_{k+1}(y_j)\bigr]=\bigl[\pi_{k+1}(v_j^{(k)}),\,\pi_{k+1}(x_j)\bigr]\cdot\bigl[\pi_{k+1}(u_j^{(k)}),\,\pi_{k+1}(y_j)\bigr]
\]
in $N_{n,k+1}$. Pulling the central factors to the front of the product over $r=1,\dots,n$ gives $\prod_{r=1}^n[\pi_{k+1}(v_{j_r}^{(k)}),\pi_{k+1}(x_{j_r})]\cdot P_k=z_k P_k=\pi_{k+1}(c)$, establishing~\eqref{eq:stroud-level} at level $k+1$.

Finally, for any fixed $m\ge 2$ and every $k\ge m+1$, we have $v_j^{(k)}\in\gamma_{k-1}(F_n)\subseteq\gamma_m(F_n)=\ker(\pi_m)$, whence $\pi_m(u_j^{(k+1)})=\pi_m(u_j^{(k)})$. Thus $\pi_m(u_j^{(k)})=\pi_m(u_j^{(m+1)})$ for all $k\ge m+1$. Defining $u_j\in\widehat{F}_n$ by $\pi_m(u_j)=\pi_m(u_j^{(m+1)})$ yields compatible elements of $\widehat{F}_n$ satisfying $\pi_m(c)=\prod_{r=1}^n[\pi_m(u_{j_r}),\pi_m(y_{j_r})]$ for every $m\ge 2$ (by applying $\pi_{m+1,m}$ to~\eqref{eq:stroud-level} at $k=m+1$), which is~\eqref{eq:stroud-prod}.
\end{proof}

\begin{proposition}\label{prop:general-upper}
Theorem~\ref{thm:sharp-costs}\textup{(1)} holds for every $n\ge 2$.
\end{proposition}

\begin{proof}
Let $R=(r_1,\dots,r_n)\in(\widehat{F}_n)^n$ be normalized. We transform $R$ into $X=(x_1,\dots,x_n)$ in $n$ sequential blocks, where block $i$ ($1\le i\le n$) modifies only entry $i$ and leaves all other entries unchanged. Before block $i$, the current tuple is $R^{(i-1)}=(x_1,\dots,x_{i-1},r_i,\dots,r_n)$, which is still normalized; note that entry $i$ has not been altered by blocks $1,\dots,i-1$, so its current value is the original element $r_i$. Since $\pi_2(x_ir_i^{-1})=1$, applying Lemma~\ref{lem:stroud} to $(y_1,\dots,y_n)=R^{(i-1)}$ with index $i$ placed first gives elements $u_{i,1},\dots,u_{i,n}\in\widehat{F}_n$ such that
\[
  x_ir_i^{-1}=[u_{i,i},r_i]\prod_{j\ne i}[u_{i,j},y_j],
\]
where the product over $j\ne i$ is taken in increasing order of $j$, and $y_j=x_j$ for $j<i$ while $y_j=r_j$ for $j>i$. Multiplying on the right by $r_i$ and pushing $r_i$ leftward past each commutator via $[u,y]r_i=r_i\,(r_i^{-1}uy(r_i^{-1}u)^{-1})(r_i^{-1}y^{-1}r_i)=r_i\,(\cc{r_i^{-1}u}{y})(\cc{r_i^{-1}}{(y^{-1})})$ yields the exact identity in $\widehat{F}_n$:
\begin{equation}\label{eq:row-correction}
  x_i=(\cc{u_{i,i}}{r_i})\prod_{j\ne i}\bigl(\cc{r_i^{-1}u_{i,j}}{y_j}\bigr)\bigl(\cc{r_i^{-1}}{(y_j^{-1})}\bigr).
\end{equation}
To execute~\eqref{eq:row-correction} on entry $i$, first apply the row conjugation $\move{i}{u_{i,i}}$, and then for each $j\ne i$ in order apply the positive slide of donor $j$ with conjugator $r_i^{-1}u_{i,j}$ followed by the negative slide of donor $j$ with conjugator $r_i^{-1}$ (using the saved element $r_i^{-1}\in\widehat{F}_n$ as part of the conjugator data, while donor $y_j$ remains unchanged throughout block $i$). Block $i$ uses $1+2(n-1)=2n-1$ general moves, so all $n$ blocks use $n(2n-1)$ general moves in $\widehat{F}_n$.

Applying $\pi_m$ gives $d_{\mathrm{gen}}^{N_{n,m}}(\pi_m(R),X)\le n(2n-1)$ for every $m\ge 2$ (any normalized tuple in $N_{n,m}$ lifts to a normalized tuple in $F_n\subset\widehat{F}_n$ by lifting each entry, since the lift already has the required abelianization). When $R\in F_n^n$ is normalized and $m\ge 2$ is fixed, lifting each conjugator from $N_{n,m}$ to a word in $F_n$ executes $n(2n-1)$ general moves in $F_n$ whose endpoint projects under $\pi_m$ to $X$, hence equals $(x_1c_1,\dots,x_nc_n)$ with $c_i\in\gamma_m(F_n)$.
\end{proof}

Each signed conjugate slide in Proposition~\ref{prop:general-upper} can also be simulated by ordinary moves without ever modifying the donor row, even temporarily.

\begin{lemma}[Recipient-only slide simulation and normal-closure multiplication]\label{lem:fixed-donor}
Let $G$ be any group and $R=(r_1,\dots,r_n)\in G^n$.
\begin{enumerate}
\item For $i\ne j$ and $g\in G$, replacing $r_i$ by $r_i\,\cc{g}{r_j}$ is achieved in $3$ ordinary moves targeting only entry $i$, namely $\move{i}{g^{-1}}$, right multiplication by $r_j$, and $\move{i}{g}$. Replacing $r_i$ by $r_i\,\cc{g}{(r_j^{-1})}$ is achieved in $5$ ordinary moves targeting only entry $i$: set $k=r_ig\in G$, invert entry $i$, apply $\move{i}{k^{-1}}$, multiply on the right by $r_j$, apply $\move{i}{k}$, and invert entry $i$ again.
\item More generally, for any $h\in\ncl{\{r_j:j\ne i\}}_G$, finitely many ordinary moves targeting only entry $i$ carry $R$ to $(r_1,\dots,r_{i-1},r_ih,r_{i+1},\dots,r_n)$, and ordinary reachability in $G^n$ is symmetric.
\end{enumerate}
\end{lemma}

\begin{proof}
In~(1), the positive rule produces $\cc{g}{((\cc{g^{-1}}{r_i})r_j)}=r_i\,\cc{g}{r_j}$. For the negative rule, prior to the final inversion entry $i$ becomes $r_i^{-1}\,\cc{k}{r_j}=r_i^{-1}(r_igr_jg^{-1}r_i^{-1})=(\cc{g}{r_j})r_i^{-1}$, whose inverse is $r_i\,\cc{g}{(r_j^{-1})}$. Part~(2) follows because every element of $\ncl{\{r_j:j\ne i\}}_G$ is a finite product of factors $\cc{g}{(r_j^{\pm 1})}$ ($j\ne i$), and each single ordinary move is reversible: $\move{i}{g}$ reverses by $\move{i}{g^{-1}}$, inversion reverses by itself, and $r_i\mapsto r_ir_j$ reverses by the $5$-move negative rule with $g=1$ (or in $3$ moves if temporary donor inversion is permitted).
\end{proof}

We close this section by recording how preliminary normalization behaves across the three cost models, explaining why any depth-independent bound must be formulated on a fixed abelianization fibre.

\begin{proposition}[Preliminary normalization]\label{prop:normalization}
Let $n\ge 2$ and let $G$ be $F_n$, $N_{n,m}$ ($m\ge 2$), or $\widehat{F}_n$. For an $n$-tuple $R\in G^n$:
\begin{enumerate}
\item $R$ can be carried to a normalized tuple by ordinary moves if and only if $\ab(R)\in\GL_n(\Z)$.
\item $R$ can be carried to a normalized tuple by general moves if and only if $\ab(R)\in\SL_n(\Z)$.
\item Even among images in $N_{n,2}\cong\Z^n$ of ordered free bases of $F_n$ with $\ab(R)\in\SL_n(\Z)$, none of $d_{\mathrm{gen}}^{N_{n,2}}(R,X)$, $d_{\mathrm{ord}}^{N_{n,2}}(R,X)$, or $d_{\mathrm{prod}}^{N_{n,2}}(R,X)$ is bounded above.
\end{enumerate}
\end{proposition}

\begin{proof}
Row conjugations fix $\ab(R)$, positive right products multiply $\ab(R)$ on the left by elementary transvections $I_n+E_{ij}\in\SL_n(\Z)$ ($i\ne j$), signed conjugate slides multiply on the left by $I_n\pm E_{ij}\in\SL_n(\Z)$, and row inversions multiply on the left by diagonal reflections $D_i=I_n-2E_{ii}$ of determinant $-1$. Since the transvections $I_n\pm E_{ij}$ ($i\ne j$) generate $\SL_n(\Z)$ by Euclidean row reduction, and adjoining $D_1$ generates $\GL_n(\Z)$ (with $I_n-E_{ij}=D_j(I_n+E_{ij})D_j$ realized by ordinary moves), claims~(1) and~(2) follow immediately.

For~(3), every $H\in\SL_n(\Z)$ is the exponent matrix of an ordered free basis $R_H$ of $F_n$ obtained from $X$ by lifting a word in $\{I_n\pm E_{ij}\}$ to Nielsen slides. In the abelianization, moving all diagonal signs to the end turns each product into a signed transvection and conjugations have no effect. Thus at most
\[
 2^n\sum_{h=0}^{p}(2n(n-1))^h \le 2^n(1+2n(n-1))^p\le 2^n(n(n-1)2^n)^p
\]
matrices can be reached from $I_n$ with product cost at most $p$. Reducing $H$ to $I_n$ requires reaching $H^{-1}$ as a move matrix. Because $\SL_n(\Z)$ is infinite for $n\ge 2$, $d_{\mathrm{prod}}^{N_{n,2}}(R_H,X)$---and a fortiori $d_{\mathrm{gen}}^{N_{n,2}}(R_H,X)$ and $d_{\mathrm{ord}}^{N_{n,2}}(R_H,X)$---is unbounded over $H\in\SL_n(\Z)$.
\end{proof}

\section{Coherent ten-move ordinary reductions in rank two}\label{sec:ordinary-upper}

Specialize now to rank $n=2$ with ordered basis $X=(x,y)$. Consider the ten-step ordinary move sequence (read from left to right)
\begin{equation}\label{eq:ten-tape}
  \move{1}{g_1}\ \move{2}{g_2}\ A\ \move{1}{g_3}\ B\ \move{1}{g_4}\ J_1\ B\ A\ J_1,
\end{equation}
consisting of four row conjugations, four positive right products ($A,B,B,A$), and two inversions of the first row ($J_1,J_1$). Let $W_0=ABJ_1BAJ_1$ be the underlying six-step bare Nielsen word obtained by erasing the four conjugations. Tracing $W_0$ on free words gives
\begin{align*}
  (x,y)&\xrightarrow{A}(xy,y)\xrightarrow{B}(xy,yxy)\xrightarrow{J_1}(y^{-1}x^{-1},yxy)\\
       &\xrightarrow{B}(y^{-1}x^{-1},y)\xrightarrow{A}(y^{-1}x^{-1}y,y)\xrightarrow{J_1}(y^{-1}xy,y),
\end{align*}
so $W_0(x,y)=(\cc{y^{-1}}{x},\cc{y^{-1}}{y})$ and its total exponent matrix is $I_2$. Note that setting $(g_1,g_2,g_3,g_4)=(y,1,1,1)$ already sends $(x,y)$ identically to $(x,y)$ in $F_2$.

\begin{lemma}[Central transfer of conjugator perturbations]\label{lem:transfer}
Let $\mathcal{T}$ be a finite sequence of ordinary moves with fixed conjugators in $F_2$ or $\widehat F_2$ whose overall \emph{move} matrix is $I_2$. Write $A_0$ for the initial exponent matrix. Immediately before $\move{i}{g}$, let $B\in\GL_2(\Z)$ be the prefix move matrix and $H=BA_0$ the current exponent matrix. For $k\ge2$, replacing $g$ by $gv$ with $v\in\gamma_{k-1}(F_2)$ adds the following central increment to the endpoint in $N_{2,k+1}$.
\begin{equation}\label{eq:transfer-col}
  B^{-1}E_{ii}H\binom{[\bar{v},\bar{x}]}{[\bar{v},\bar{y}]}\in L_k^2,
\end{equation}
Here $\bar v$ is the class in $L_{k-1}$. Increments from several such changes add. On normalized inputs $B=H$, giving the projector $H^{-1}E_{ii}H$.
\end{lemma}

\begin{proof}
For completed data, use word representatives at level $k+1$ throughout this calculation. Let $u_i$ be the $i$-th entry immediately before $\move{i}{g}$. In $N_{2,k+1}$, we have $\cc{gv}{u_i}=\cc{g}{([v,u_i]u_i)}=(\cc{g}{[v,u_i]})(\cc{g}{u_i})$. Because $v\in\gamma_{k-1}(F_2)$, the commutator $[v,u_i]$ lies in $\gamma_k(F_2)$ and its image in $N_{2,k+1}$ belongs to the central subgroup $L_k\subseteq Z(N_{2,k+1})$. Therefore $\cc{g}{[v,u_i]}\equiv [v,u_i]\pmod{\gamma_{k+1}(F_2)}$ regardless of the degree-one part of $g$. Writing $u_i=x^{H_{i1}}y^{H_{i2}}w$ with $w\in\gamma_2(F_2)$, we have $[v,w]\in[\gamma_{k-1}(F_2),\gamma_2(F_2)]\subseteq\gamma_{k+1}(F_2)$, so~\eqref{eq:comm-prod} yields $[v,u_i]\equiv H_{i1}[\bar{v},\bar{x}]+H_{i2}[\bar{v},\bar{y}]$ in $L_k$; in vector form across the two rows, the central increment immediately after $\move{i}{g}$ is $E_{ii}H([\bar{v},\bar{x}],[\bar{v},\bar{y}])^{\mathsf{T}}$.

Every subsequent move in $\mathcal{T}$ acts centrally on increments in $L_k^2$: conjugations act trivially because $L_k\subseteq Z(N_{2,k+1})$, positive right products add the donor increment to the recipient increment, and inversions negate the target row's increment. Thus the product of the elementary matrices of the moves following $\move{i}{g}$ acts on the left of the column in $L_k^2$. Since the prefix up to $\move{i}{g}$ has matrix $B$ and the full sequence $\mathcal{T}$ has matrix $I_2$, the remaining suffix has matrix $B^{-1}$, yielding~\eqref{eq:transfer-col} and linearity across simultaneous perturbations $v_1,\dots,v_q\in\gamma_{k-1}(F_2)$.
\end{proof}

\begin{proposition}[Coherent ten-move ordinary upper bound]\label{prop:ordinary-upper}
For every normalized pair $R\in(\widehat{F}_2)^2$, there exist $g_1,g_2,g_3,g_4\in\widehat{F}_2$ such that the ten-step ordinary sequence~\eqref{eq:ten-tape} carries $R$ to $X=(x,y)$ in $\widehat{F}_2$, and hence its projection carries $\pi_m(R)$ to $X$ in $N_{2,m}$ in at most $10$ ordinary moves (and $4$ positive right products) for every $m\ge 2$.
\end{proposition}

\begin{proof}
Along~\eqref{eq:ten-tape}, the exponent matrices immediately before $\move{1}{g_1}$, $\move{2}{g_2}$, $\move{1}{g_3}$, and $\move{1}{g_4}$ are respectively $I_2$, $I_2$, $U=\mat{1}{1}{0}{1}$, and $V=\mat{1}{0}{1}{1}U=\mat{1}{1}{1}{2}$. The four corresponding matrices $H^{-1}E_{ii}H$ in~\eqref{eq:transfer-col} are $P_0$, $I_2-P_0$, $P_1$, and $P_2$, where
\begin{equation}\label{eq:projectors-basis}
\begin{split}
  P_0 &= E_{11}=\mat{1}{0}{0}{0},\qquad P_1=U^{-1}E_{11}U=\mat{1}{1}{0}{0},\\
  P_2 &= V^{-1}E_{11}V=\mat{2}{2}{-1}{-1}.
\end{split}
\end{equation}
The quadruple $(P_0,I_2-P_0,P_1,P_2)$ forms a $\Z$-basis of $\M_2(\Z)$: for any $\mat{a}{b}{c}{d}\in\M_2(\Z)$, direct expansion confirms that
\begin{equation}\label{eq:matrix-coords}
  \mat{a}{b}{c}{d}=(a-b)P_0+(d-c)(I_2-P_0)+(b+2c)P_1+(-c)P_2.
\end{equation}

We now lift solutions inductively across $N_{2,k}$ ($k\ge 2$). At $k=2$, set $g^{(2)}=(1,1,1,1)$; since $\pi_2(R)=X$ and $W_0$ has net exponent matrix $I_2$,~\eqref{eq:ten-tape} sends $\pi_2(R)$ to $X$ in $N_{2,2}$. Given word tuples $g^{(k)}=(g_1^{(k)},g_2^{(k)},g_3^{(k)},g_4^{(k)})\in F_2^4$ carrying $\pi_k(R)$ to $X$ in $N_{2,k}$ ($k\ge 2$), let $(x z_1,y z_2)\in N_{2,k+1}^2$ be the output of~\eqref{eq:ten-tape} with parameters $\pi_{k+1}(g^{(k)})$ on $\pi_{k+1}(R)$, where $z_1,z_2\in L_k$. By~\eqref{eq:lie-surjection}, choose $\bar{a},\bar{b},\bar{c},\bar{d}\in L_{k-1}$ such that $-z_1=[\bar{a},\bar{x}]+[\bar{b},\bar{y}]$ and $-z_2=[\bar{c},\bar{x}]+[\bar{d},\bar{y}]$ in $L_k$. Lifting the four linear combinations
\[
  (\bar{a}-\bar{b},\ \bar{d}-\bar{c},\ \bar{b}+2\bar{c},\ -\bar{c})\in L_{k-1}^4
\]
to words $(v_1^{(k)},v_2^{(k)},v_3^{(k)},v_4^{(k)})\in\gamma_{k-1}(F_2)^4$ and setting $g_r^{(k+1)}=g_r^{(k)}v_r^{(k)}$ ($1\le r\le 4$), Lemma~\ref{lem:transfer} and~\eqref{eq:matrix-coords} add precisely $(-z_1,-z_2)^{\mathsf{T}}$ to the output in $N_{2,k+1}$, yielding $X$. Just as in Lemma~\ref{lem:stroud}, $\pi_m(g_r^{(k)})=\pi_m(g_r^{(m+1)})$ for every $k\ge m+1$, so $\pi_m(g_r)=\pi_m(g_r^{(m+1)})$ defines coherent conjugators $g_1,g_2,g_3,g_4\in\widehat{F}_2$ solving the reduction in $\widehat{F}_2$ and in every $N_{2,m}$.
\end{proof}

Before passing to class three, we settle the small-depth rows $N_{2,2}$ and $N_{2,3}$ of Table~\ref{tab:costs}.

\begin{proposition}[Sharp costs in classes one and two]\label{prop:small-class}
In $N_{2,2}\cong\Z^2$, every normalized pair already equals $X$, so all three worst-case costs are $0$. In $N_{2,3}$, the worst-case normalized costs are $d_{\mathrm{gen}}^{N_{2,3}}=2$, $d_{\mathrm{ord}}^{N_{2,3}}=2$, and $d_{\mathrm{prod}}^{N_{2,3}}=0$, all attained by the ordinarily trivial pair $R_0=(\cc{y^{-1}}{x},\cc{x}{y})\in F_2^2$.
\end{proposition}

\begin{proof}
The statement for $N_{2,2}$ is tautological. In $N_{2,3}=F_2/\gamma_3(F_2)$, the commutator subgroup $L_2=\gamma_2(F_2)/\gamma_3(F_2)$ is central and cyclic, generated by $c=[x,y]$. Every normalized pair in $N_{2,3}^2$ therefore has the form $(x c^\alpha, y c^\beta)$ for $\alpha,\beta\in\Z$. Since $[y^\alpha,x]=c^{-\alpha}$ and $[x^{-\beta},y]=c^{-\beta}$ in $N_{2,3}$, applying $\move{1}{y^\alpha}$ followed by $\move{2}{x^{-\beta}}$ sends $(x c^\alpha, y c^\beta)$ to $(x,y)$ in at most $2$ ordinary conjugations (hence $0$ products and at most $2$ general moves). Conversely, the pair $R_0=(\cc{y^{-1}}{x},\cc{x}{y})$ is normalized, reaches $(x,y)$ in $F_2$ in two conjugations, and projects in $N_{2,3}$ to $(x c,y c)$, where both entries differ from $(x,y)$ because $c\notin\gamma_3(F_2)$ by the expansion in Section~\ref{sec:general-lower}. Since any single move alters only one entry of the pair, at least $2$ moves are required under both $d_{\mathrm{gen}}^{N_{2,3}}$ and $d_{\mathrm{ord}}^{N_{2,3}}$.
\end{proof}

\begin{remark}\label{rem:higher-rank-class2}
The zero-product reduction in $N_{2,3}$ is specific to rank two, where $\operatorname{rank} L_2=\binom{2}{2}=1$: in $N_{n,3}$ for $n\ge 3$, $L_2\cong\Lambda^2(\Z^n)$ has rank $\binom{n}{2}$, whereas conjugating $x_1$ reaches only the $(n-1)$-dimensional span of $\{[x_j,x_1]:j\ne 1\}$ and cannot eliminate an error $[x_2,x_3]$ without slides from other rows. Indeed~\eqref{eq:lie-surjection} gives generation, and independence follows by taking degree-two coefficients of $X_iX_j$, $i<j$, in the expansion below. With no products, even allowing inversions only gives signed conjugates of individual rows, with the final signs forced by abelianization.
\end{remark}

\section{The class-three witness and the general lower bound}\label{sec:general-lower}

Work in $N_4=N_{2,4}=F_2/\gamma_4(F_2)$ and set
\begin{equation}\label{eq:cde}
  c=[x,y],\qquad d=[c,x],\qquad e=[c,y].
\end{equation}
To verify normal forms explicitly, embed $F_2$ via Magnus's homomorphism~\cite[\S2, Satz~I, p.~263]{Magnus1935} into the unit group of the formal noncommutative power series ring $\Z\langle\!\langle X_1,X_2\rangle\!\rangle$ by sending $x\mapsto 1+X_1$ and $y\mapsto 1+X_2$ (with $x^{-1}\mapsto\sum_{j\ge 0}(-1)^j X_1^j$ and $y^{-1}\mapsto\sum_{j\ge 0}(-1)^j X_2^j$). If $u-1$ and $v-1$ have lowest degrees $a,b\ge 1$ with homogeneous leading parts $U$ and $V$, then $[u,v]=1+(UV-VU)+\text{higher degree}$. Hence $c=1+(X_1X_2-X_2X_1)+O(3)$, while
\begin{align*}
  d &= 1+(-X_1^2X_2+2X_1X_2X_1-X_2X_1^2)+O(4),\\
  e &= 1+(X_1X_2^2-2X_2X_1X_2+X_2^2X_1)+O(4).
\end{align*}
Together with generation by~\eqref{eq:lie-surjection} and vanishing in degrees below $j$ on $\gamma_j$, this proves the following. The element $c$ generates $L_2\cong\Z$, every element of $N_3=N_4/L_3$ has a unique expression $x^a y^b c^u$ with $(a,b,u)\in\Z^3$, and $(d,e)$ forms a $\Z$-basis of $L_3=\gamma_3(N_4)\cong\Z^2$ since the coefficient pairs of $d$ and $e$ at $(X_1^2X_2,X_1X_2^2)$ are $(-1,0)$ and $(0,1)$.

For any pair $U=(u_1,u_2)\in N_4^2$ and any matrix $Z=\mat{z_{11}}{z_{12}}{z_{21}}{z_{22}}\in\M_2(\Z)$, denote its central shift by
\begin{equation}\label{eq:central-shift}
  U[Z]=\bigl(u_1 d^{z_{11}}e^{z_{12}},\ u_2 d^{z_{21}}e^{z_{22}}\bigr)\in N_4^2.
\end{equation}

\begin{lemma}[Central translation invariance]\label{lem:central-translation}
Let $\mathcal{S}$ be any sequence of general moves or ordinary moves in $N_4$ with fixed conjugator parameters in $N_4$ and net exponent matrix $H\in\GL_2(\Z)$. For every $U\in N_4^2$ and $Z\in\M_2(\Z)$, one has $\mathcal{S}(U[Z])=(\mathcal{S}(U))[HZ]$. In particular, if $U$ and $\mathcal{S}(U)$ are normalized, then $H=I_2$, so $d_\bullet^{N_4}(X[-Z],X)=d_\bullet^{N_4}(X,X[Z])$ for each $d_\bullet\in\{d_{\mathrm{gen}},d_{\mathrm{ord}},d_{\mathrm{prod}}\}$.
\end{lemma}

\begin{proof}
Because $d,e\in Z(N_4)$ are central, for any $\zeta_1,\zeta_2\in L_3$ we have $\cc{g}{(u_i\zeta_i)}=(\cc{g}{u_i})\zeta_i$, $(u_i\zeta_i)^{-1}=u_i^{-1}\zeta_i^{-1}$, $(u_i\zeta_i)(u_j\zeta_j)=(u_iu_j)(\zeta_i\zeta_j)$, and $(u_i\zeta_i)\,\cc{g}{((u_j\zeta_j)^\epsilon)}=(u_i\,\cc{g}{(u_j^\epsilon)})(\zeta_i\zeta_j^\epsilon)$. By induction on path length, the central factor matrix multiplies on the left by $H$. If $\ab(U)=\ab(\mathcal{S}(U))=I_2$, then $HI_2=I_2$, so $H=I_2$; applying the same move sequence with identical conjugators translates paths $X[-Z]\to X$ bijectively onto paths $X\to X[Z]$.
\end{proof}

Define our target class-three displacement matrix
\begin{equation}\label{eq:T-def}
  T=\mat{23}{6}{6}{17}\in\M_2(\Z).
\end{equation}

\begin{proposition}[Literal free-group witness]\label{prop:free-witness}
In $F_2$, set $c=[x,y]$ and fix the four words
\begin{equation}\label{eq:witness-g}
  (g_1,g_2,g_3,g_4)=(yc^{17},\ c^{11},\ c^{18},\ c^{-6})\in F_2^4.
\end{equation}
Let $(r,s)\in F_2^2$ be the pair obtained by applying the inverse of the ten-step map~\eqref{eq:ten-tape} with parameters~\eqref{eq:witness-g} to $(x,y)$. Then:
\begin{enumerate}
\item $(r,s)$ is normalized, has reduced word lengths $(|r|,|s|)=(279,93)$, projects in $N_4$ to $\pi_4(r,s)=X[-T]$, and satisfies $d_{\mathrm{ord}}^{F_2}((r,s),X)\le 10$ and $d_{\mathrm{prod}}^{F_2}((r,s),X)\le 4$.
\item $(r,s)$ also satisfies $d_{\mathrm{gen}}^{F_2}((r,s),X)\le 6$.
\end{enumerate}
\end{proposition}

\begin{proof}
By definition, applying the forward ten-step ordinary sequence~\eqref{eq:ten-tape} with fixed parameters~\eqref{eq:witness-g} carries $(r,s)$ to $(x,y)$ in $F_2$, giving $d_{\mathrm{ord}}^{F_2}((r,s),X)\le 10$ and $d_{\mathrm{prod}}^{F_2}((r,s),X)\le 4$; direct free reduction of the ten inverse steps yields $|r|=279$ and $|s|=93$. Let $\Phi\colon F_2^2\to F_2^2$ be the forward map of~\eqref{eq:ten-tape} with parameters~\eqref{eq:witness-g}, and let $\Phi_0$ be the corresponding map with parameters $(y,1,1,1)$. As noted before Lemma~\ref{lem:transfer}, $\Phi_0(x,y)=(x,y)$. In $N_3$, the element $c\in\gamma_2(F_2)$ is central, so conjugating by powers of $c$ acts as the identity and $\Phi$ induces the same bijection on $N_3^2$ as $\Phi_0$; hence $\pi_3(r,s)=(x,y)$, which implies $\ab(r,s)=I_2$ and $\pi_4(r,s)=X[Z]$ for some $Z\in\M_2(\Z)$. By~\eqref{eq:matrix-coords}, the coordinates of $T=\mat{23}{6}{6}{17}$ in $(P_0,I_2-P_0,P_1,P_2)$ are $(23-6,17-6,6+12,-6)=(17,11,18,-6)$. Applying Lemma~\ref{lem:transfer} at $k=3$ to the perturbations $v_i=c^{m_i}\in\gamma_2(F_2)$ around $(y,1,1,1)$ gives $\Phi(X)=\Phi_0(X)[T]=X[T]$ in $N_4$. By Lemma~\ref{lem:central-translation}, $(x,y)=\Phi(X[Z])=X[T+Z]$ in $N_4$, forcing $Z=-T$.

For~(2), track the pair along the ten-step forward path~\eqref{eq:ten-tape} starting from $(r,s)$ in factored form $(\cc{h_1}{(u_1^{\epsilon_1})},\cc{h_2}{(u_2^{\epsilon_2})})$, initialized at $h_1=h_2=1$, $\epsilon_1=\epsilon_2=+1$, and $(u_1,u_2)=(r,s)$. Each row conjugation $\move{i}{g}$ updates $h_i\gets gh_i$ with no move on $(u_1,u_2)$; each inversion $J_1$ flips $\epsilon_1\gets -\epsilon_1$ with no move on $(u_1,u_2)$. At each of the four positive right products $i\gets ij$ ($j=3-i$), set $D=\cc{h_i^{-1}h_j}{(u_j^{\epsilon_j})}$. If $\epsilon_i=+1$, then $(\cc{h_i}{u_i})(\cc{h_j}{(u_j^{\epsilon_j})})=\cc{h_i}{(u_iD)}$, so we update $u_i\gets u_iD$ by one general slide. If $\epsilon_i=-1$, then $(\cc{h_i}{(u_i^{-1})})(\cc{h_j}{(u_j^{\epsilon_j})})=\cc{h_i}{((D^{-1}u_i)^{-1})}$, and since $D^{-1}u_i=u_i\,\cc{u_i^{-1}}{(D^{-1})}=u_i\,\cc{u_i^{-1}h_i^{-1}h_j}{(u_j^{-\epsilon_j})}$, we again update $u_i$ by a single general slide. Because $J_1$ occurs twice and $J_2$ does not occur, the signs terminate at $(\epsilon_1,\epsilon_2)=(+1,+1)$, so four general slides followed by the two row conjugations $\move{1}{h_1}$ and $\move{2}{h_2}$ carry $(r,s)$ to $(x,y)$ in $F_2$.
\end{proof}

The lower bounds in $N_4$ rest on a directional constraint for commutators and opposite-sign conjugate pairs lying in the centre $L_3$.

\begin{lemma}[Class-three direction test]\label{lem:direction}
Let $w\in N_4$ have primitive exponent vector $v=(v_1,v_2)\in\Z^2$.
\begin{enumerate}
\item If $g\in N_4$ satisfies $[g,w]\in L_3$, then $[g,w]=d^{kv_1}e^{kv_2}$ for some $k\in\Z$; in particular, its coordinate vector in the basis $(d,e)$ of $L_3$ is an integer multiple of $v$.
\item If $g_1,g_2\in N_4$ and $\epsilon\in\{\pm 1\}$ satisfy $(\cc{g_1}{(w^\epsilon)})(\cc{g_2}{(w^{-\epsilon})})\in L_3$, then the coordinate vector of $(\cc{g_1}{(w^\epsilon)})(\cc{g_2}{(w^{-\epsilon})})$ in $(d,e)$ is likewise an integer multiple of $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), let $u=(u_1,u_2)\in\Z^2$ be the exponent vector of $g$. In $N_3=N_4/L_3$, we have $[g,w]\equiv c^{u_1v_2-u_2v_1}\pmod{L_3}$. Since $[g,w]\in L_3$, we obtain $u_1v_2-u_2v_1=0$. Because $v\in\Z^2$ is primitive, $u=mv$ for some $m\in\Z$, so $gw^{-m}$ has zero exponent vector and therefore lies in $\gamma_2(N_4)=\langle c\rangle L_3$. Write $g=c^k\zeta w^m$ with $k\in\Z$ and $\zeta\in L_3\subseteq Z(N_4)$. Since $\zeta$ is central and $w^m$ commutes with $w$, we have $\cc{g}{w}=\cc{c^k}{w}=[c^k,w]w$, whence $[g,w]=[c^k,w]=[c,x^{v_1}y^{v_2}]^k=d^{kv_1}e^{kv_2}$.

For~(2), set $P=(\cc{g_1}{(w^\epsilon)})(\cc{g_2}{(w^{-\epsilon})})\in L_3\subseteq Z(N_4)$. Conjugating by $g_2^{-1}$ gives $P=[g_2^{-1}g_1,w^\epsilon]$. Apply~(1) to $w^\epsilon$, whose exponent vector generates the same lattice as that of $w$.
\end{proof}

\begin{remark}\label{rem:four-factor}
Restricting Lemma~\ref{lem:direction}(2) to \emph{two} opposite conjugates is indispensable: a product of four signed conjugates of $w$ lying in $L_3$ need not be parallel to $v$. Indeed, for $w=x$ with $v=(1,0)$, one computes in $N_4$ that $\cc{y}{x}=c^{-1}x$, $\cc{y}{c}=e^{-1}c$, and $\cc{y^2}{x}=c^{-2}ex$, while $x^{-1}c=dcx^{-1}$; consequently
\[
  (\cc{y^2}{x})(\cc{y}{(x^{-1})})(\cc{y}{(x^{-1})})x=(c^{-2}ex)(x^{-1}c)(x^{-1}c)x=(c^{-1}e)(cd)=de\in L_3,
\]
whose coordinate vector $(1,1)$ is not parallel to $(1,0)$.
\end{remark}

\begin{proposition}[Sharp general lower bound in class three]\label{prop:general-lower}
In $N_4$, the pair $X[-T]$ with $T=\mat{23}{6}{6}{17}$ satisfies $d_{\mathrm{gen}}^{N_4}(X[-T],X)=6$.
\end{proposition}

\begin{proof}
 Proposition~\ref{prop:free-witness}(2) gives $d_{\mathrm{gen}}^{N_4}(X[-T],X)\le 6$. By Lemma~\ref{lem:central-translation}, it suffices to show that no sequence of at most $5$ general moves in $N_4$ carries $X=(x,y)$ to $X[T]=(xd^{23}e^6,yd^6e^{17})$.

First commute every row conjugation past all subsequent slides to the end of the sequence without increasing the move count: if $\move{i}{h}$ precedes a slide into entry $i$ appending $D=\cc{g}{(u_j^\epsilon)}$, then $(\cc{h}{u_i})D=\cc{h}{(u_i\,\cc{h^{-1}g}{(u_j^\epsilon)})}$ replaces the pair by a slide with conjugator $h^{-1}g$ followed by $\move{i}{h}$; if $\move{j}{h}$ precedes a slide from donor $j$ with conjugator $g$, then $\cc{g}{((\cc{h}{u_j})^\epsilon)}=\cc{gh}{(u_j^\epsilon)}$ replaces the pair by a slide with conjugator $gh$ followed by $\move{j}{h}$. Merging trailing conjugations on the same row and commuting trailing conjugations on distinct rows, any path of cost at most $5$ becomes a sequence of $s$ slides followed by at most one nontrivial trailing conjugation on row $1$ and at most one on row $2$, with $s+q\le 5$, where $q\in\{0,1,2\}$ is the number of nontrivial trailing conjugations.

If row $i\in\{1,2\}$ receives no slides at all, its final value is $\cc{h_i}{x_i}=x_i d^{T_{i1}}e^{T_{i2}}$, so $[h_i,x_i]=d^{T_{i1}}e^{T_{i2}}\in L_3$. Lemma~\ref{lem:direction}(1) then forces $(T_{i1},T_{i2})$ to be parallel to $e_i$, contradicting $T_{12}=6\ne 0$ (for $i=1$) and $T_{21}=6\ne 0$ (for $i=2$). Thus both rows receive at least one slide.

Projecting exponent matrices modulo $2$ into $\GL_2(\mathbb{F}_2)\cong S_3$, each slide acts as one of the two distinct transpositions $\bar{E}_A=\mat{1}{1}{0}{1}$ or $\bar{E}_B=\mat{1}{0}{1}{1}$, and their product must equal $I_2$. By permutation parity in $S_3$, $s$ is even; since $s\ge 2$ and $\bar{E}_A\bar{E}_B,\bar{E}_B\bar{E}_A$ have order $3$ in $\GL_2(\mathbb{F}_2)$, we cannot have $s=2$ when both transpositions occur. Therefore $s=4$ and $q\le 1$, so at least one row has \emph{no} trailing conjugation.

In $\SL_2(\Z)$, a product of four signed elementary shears $E_A^{\pm 1},E_B^{\pm 1}$ containing both types can equal $I_2$ only if a consecutive pair cancels: four alternating single shears satisfy $\mat{1}{\alpha}{0}{1}\mat{1}{0}{\beta}{1}\mat{1}{\gamma}{0}{1}=\mat{1}{0}{-\delta}{1}$ ($\alpha,\beta,\gamma,\delta\in\{\pm 1\}$), whose $(1,1)$-entry $1+\alpha\beta\in\{0,2\}$ cannot equal $1$, while combining adjacent equal recipients into two or three alternating nonzero runs $\mat{1}{m}{0}{1}\mat{1}{0}{k}{1}$ or $\mat{1}{m}{0}{1}\mat{1}{0}{k}{1}\mat{1}{l}{0}{1}$ leaves $(2,1)$-entry $k\ne 0$. Cancelling a consecutive inverse pair leaves another inverse pair, so the sequence of recipient indices $(i_1,i_2,i_3,i_4)$ is $(1,1,2,2)$, $(2,2,1,1)$, $(1,2,2,1)$, or $(2,1,1,2)$, with opposite signs on the two slides into each row.

\smallskip\noindent\emph{Separated orders $(1,1,2,2)$ and $(2,2,1,1)$.} By symmetry (interchanging $x\leftrightarrow y$ and rows $1\leftrightarrow 2$, which replaces $T$ by $-\mat{17}{6}{6}{23}$ as checked in Section~\ref{sec:ordinary-lower}), consider $(1,1,2,2)$. Moves $1$ and $2$ leave row $2$ equal to $y$ and turn row $1$ into $u_1=xP_1$, where $P_1=(\cc{g_1}{(y^{\epsilon_1})})(\cc{g_2}{(y^{-\epsilon_1})})$ and $\ab(u_1)=(1,0)$. Moves $3$ and $4$ leave row $1$ equal to $u_1$ and turn row $2$ into $u_2=yP_2$, where $P_2=(\cc{g_3}{(u_1^{\epsilon_2})})(\cc{g_4}{(u_1^{-\epsilon_2})})$. If row $1$ has no trailing conjugation, then $u_1=xd^{23}e^6$, so $P_1=d^{23}e^6\in L_3$; Lemma~\ref{lem:direction}(2) applied to $w=y$ ($v=(0,1)$) forces $(23,6)$ to be parallel to $(0,1)$, contradicting $23\ne 0$. If row $2$ has no trailing conjugation, then $u_2=yd^6e^{17}$, so $P_2=d^6e^{17}\in L_3$; Lemma~\ref{lem:direction}(2) applied to $w=u_1$ ($v=(1,0)$) forces $(6,17)$ to be parallel to $(1,0)$, contradicting $17\ne 0$.

\smallskip\noindent\emph{Nested orders $(1,2,2,1)$ and $(2,1,1,2)$.} Consider $(1,2,2,1)$ with first sign $\epsilon\in\{\pm 1\}$, so the four signs are $(\epsilon,\eta,-\eta,-\epsilon)$. Slide $1$ produces $u_1^{(1)}=x\,\cc{g_1}{(y^\epsilon)}$ of primitive exponent vector $(1,\epsilon)$, with $u_2^{(1)}=y$. Slides $2$ and $3$ hold donor $u_1^{(1)}$ fixed and turn row $2$ into $u_2^{(3)}=yP_2$, where $P_2=(\cc{g_2}{((u_1^{(1)})^\eta)})(\cc{g_3}{((u_1^{(1)})^{-\eta})})$. Slide $4$ turns row $1$ into $u_1^{(4)}=x\,(\cc{g_1}{(y^\epsilon)})(\cc{g_4}{((u_2^{(3)})^{-\epsilon})})$.
\begin{itemize}
\item If row $2$ has no trailing conjugation, then $u_2^{(3)}=yd^6e^{17}$, so $P_2=d^6e^{17}\in L_3$. Lemma~\ref{lem:direction}(2) applied to $w=u_1^{(1)}$ ($v=(1,\epsilon)$) forces $(6,17)$ to be parallel to $(1,\epsilon)$, requiring $17=\pm 6$, false.
\item If row $1$ has no trailing conjugation, let $\move{2}{h}$ be the trailing conjugation on row $2$, so $\cc{h}{(u_2^{(3)})}=yz_2$ with $z_2=d^6e^{17}\in L_3\subseteq Z(N_4)$. Conjugating by $h^{-1}$ gives $u_2^{(3)}=(\cc{h^{-1}}{y})z_2$. Substituting into slide $4$ and pulling out the central factor $z_2^{-\epsilon}$ yields
\[
  x z_1=u_1^{(4)}=x\,(\cc{g_1}{(y^\epsilon)})\bigl(\cc{g_4h^{-1}}{(y^{-\epsilon})}\bigr)z_2^{-\epsilon},\qquad z_1=d^{23}e^6.
\]
Hence $(\cc{g_1}{(y^\epsilon)})(\cc{g_4h^{-1}}{(y^{-\epsilon})})=z_1z_2^\epsilon\in L_3$. Lemma~\ref{lem:direction}(2) applied to $w=y$ ($v=(0,1)$) forces $(23,6)+\epsilon(6,17)=(23\pm 6,6\pm 17)$ to be parallel to $(0,1)$, requiring $23=\mp 6$, false.
\end{itemize}
Order $(2,1,1,2)$ similarly requires $23=\pm 6$ or $17=\mp 6$. Thus five general moves never suffice.
\end{proof}

\begin{corollary}[Sharp product-only lower bound]\label{cor:product-lower}
In $N_4$, the pair $X[-T]$ satisfies $d_{\mathrm{prod}}^{N_4}(X[-T],X)=4$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:free-witness}(1) gives $d_{\mathrm{prod}}^{N_4}(X[-T],X)\le 4$. Conversely, suppose an ordinary path in $N_4$ from $X$ to $X[T]$ uses $p$ positive right products and arbitrarily many conjugations and inversions. Tracking $(\cc{h_1}{(u_1^{\epsilon_1})},\cc{h_2}{(u_2^{\epsilon_2})})$ exactly as in the proof of Proposition~\ref{prop:free-witness}(2) produces $p$ general slides on $(u_1,u_2)$ starting from $(x,y)$ such that $\cc{h_i}{(u_i^{\epsilon_i})}=x_i d^{T_{i1}}e^{T_{i2}}$ for $i=1,2$. If row $i$ received zero slides, then $u_i=x_i$, so $\ab(\cc{h_i}{(x_i^{\epsilon_i})})=\epsilon_i e_i=e_i$ forces $\epsilon_i=+1$ and $[h_i,x_i]=d^{T_{i1}}e^{T_{i2}}\in L_3$, again contradicting $T_{12}=T_{21}=6\ne 0$ by Lemma~\ref{lem:direction}(1). Thus both $\bar{E}_A$ and $\bar{E}_B$ occur in the product of $p$ transpositions in $\GL_2(\mathbb{F}_2)\cong S_3$ multiplying to $I_2$, forcing $p$ even and $p\ne 2$, hence $p\ge 4$.
\end{proof}

\section{The ten-move ordinary lower bound}\label{sec:ordinary-lower}

We now prove that $d_{\mathrm{ord}}^{N_4}(X[-T],X)=10$, completing Theorem~\ref{thm:sharp-costs}. By Proposition~\ref{prop:free-witness}(1) and Lemma~\ref{lem:central-translation}, it suffices to rule out any ordinary path in $N_4$ of total length at most $9$ from $X=(x,y)$ to $X[T]$. Lift each conjugator along a putative path to $F_2$, let $W=M_1\cdots M_L$ ($M_s\in\{A,B,J_1,J_2\}$) be the bare Nielsen word obtained by erasing all conjugations, and let $V^{(s)}=(v_1^{(s)},v_2^{(s)})\in F_2^2$ ($0\le s\le L$) be the bare free basis in gap $s$ (with $V^{(0)}=(x,y)$ and $V^{(s)}=M_s(V^{(s-1)})$), with exponent matrix $H_s=\ab(V^{(s)})\in\GL_2(\Z)$. Since $H_L=I_2$, Nielsen's rank-two automorphism theorem~\cite{Nielsen1918} (see~\cite[p.~7, after (2.3)]{LeeXu2020}) implies that $\ker(\Aut(F_2)\to\GL_2(\Z))=\Inn(F_2)$, so there exists a unique word $p\in F_2$ such that $V^{(L)}=(\cc{p}{x},\cc{p}{y})$.

\begin{lemma}[Central-simultaneous conjugation decomposition]\label{lem:simultaneous-decomp}
Suppose an ordinary path in $N_4$ from $X$ to $X[Z]$ ($Z\in\M_2(\Z)$) has bare Nielsen word $W=M_1\cdots M_L$ with $V^{(L)}=(\cc{p}{x},\cc{p}{y})$, and $q$ row conjugations $\move{i_1}{g_1},\dots,\move{i_q}{g_q}$ occurring in chronological order in gaps $0\le s_1\le\dots\le s_q\le L$. Set $j_r=3-i_r$. Then there exist integers $t_1,\dots,t_q,k_1,\dots,k_q,\rho\in\Z$ such that
\begin{align}
  (v_{j_1}^{(s_1)})^{t_1}(v_{j_2}^{(s_2)})^{t_2}\cdots (v_{j_q}^{(s_q)})^{t_q}\,p &\equiv c^\rho \pmod{\gamma_3(F_2)},\label{eq:donor-product}\\
  Z &= \rho I_2 + \sum_{r=1}^q k_r H_{s_r}^{-1}E_{i_r i_r}H_{s_r}.\label{eq:projector-sum}
\end{align}
\end{lemma}

\begin{proof}
We verify by induction through the steps of the path that in $N_4^2$ the current pair $U=(u_1,u_2)$ always has the form $(\cc{h}{v_1^{(s)}},\cc{h}{v_2^{(s)}})[Y]$ for some $h\in N_4$ and $Y\in\M_2(\Z)$, initialized at $h=1$ and $Y=0$. Across a bare move $M_{s+1}$ with elementary matrix $E_{M_{s+1}}$, conjugation by $h$ is an automorphism of $N_4$ and central shifts lie in $Z(N_4)$, so $h$ is unchanged and $Y\gets E_{M_{s+1}}Y$.

At a row conjugation $\move{i}{g}$ in gap $s$ (with $j=3-i$), $\ab(u_1,u_2)=H_s\in\GL_2(\Z)$, so there exist unique $t,b\in\Z$ such that $\ab(g)=\ab(u_j^t u_i^b)$. Then $u_j^{-t}gu_i^{-b}\in\gamma_2(N_4)=\langle c\rangle L_3$, giving $g=u_j^t c^k\zeta u_i^b$ for a unique $k\in\Z$ and some $\zeta\in L_3\subseteq Z(N_4)$. Because $u_i^b$ commutes with $u_i$ and $\zeta$ is central,
\[
  \cc{g}{u_i}=\cc{u_j^t}{(\cc{c^k}{u_i})}=\cc{u_j^t}{\bigl(u_i d^{k H_{s,i1}}e^{k H_{s,i2}}\bigr)}=(\cc{u_j^t}{u_i})\,d^{k H_{s,i1}}e^{k H_{s,i2}}.
\]
Meanwhile row $j$ is untouched, and since $u_j^t$ commutes with $u_j$, we have $u_j=\cc{u_j^t}{u_j}$. Because $u_j=(\cc{h}{v_j^{(s)}})z_j$ with $z_j\in Z(N_4)$, conjugating both rows by $u_j^t$ coincides with conjugating both rows by $h(v_j^{(s)})^t h^{-1}$, which replaces $\cc{h}{v_\ell^{(s)}}$ by $\cc{h(v_j^{(s)})^t}{v_\ell^{(s)}}$ ($\ell=1,2$). Thus $h$ updates to $h(v_j^{(s)})^t$, and $Y$ increases by $kE_{ii}H_s$, which subsequent bare moves multiply on the left by $E_{M_L}\cdots E_{M_{s+1}}=H_s^{-1}$.

At the end of the path, writing $h_{\mathrm{tot}}=\pi_4((v_{j_1}^{(s_1)})^{t_1}\cdots (v_{j_q}^{(s_q)})^{t_q}p)$, we obtain
\[
  X[Z]=\bigl(\cc{h_{\mathrm{tot}}}{x},\,\cc{h_{\mathrm{tot}}}{y}\bigr)\left[\sum_{r=1}^q k_r H_{s_r}^{-1}E_{i_r i_r}H_{s_r}\right]\qquad\text{in }N_4^2.
\]
Projecting to $N_3=N_4/L_3$ forces $\cc{h_{\mathrm{tot}}}{x}\equiv x$ and $\cc{h_{\mathrm{tot}}}{y}\equiv y\pmod{L_3}$, so the image of $h_{\mathrm{tot}}$ belongs to $Z(N_3)=\langle c\rangle$, giving~\eqref{eq:donor-product} for a unique $\rho\in\Z$ and $h_{\mathrm{tot}}=c^\rho\zeta_{\mathrm{tot}}$ ($\zeta_{\mathrm{tot}}\in L_3$). Since $\cc{c^\rho}{x}=xd^\rho$ and $\cc{c^\rho}{y}=ye^\rho$ in $N_4$, we have $(\cc{h_{\mathrm{tot}}}{x},\cc{h_{\mathrm{tot}}}{y})=X[\rho I_2]$, and linear independence of $(d,e)$ in $L_3$ yields~\eqref{eq:projector-sum}.
\end{proof}

\begin{lemma}[Combinatorial reduction to twelve bare loops]\label{lem:twelve-words}
Along any ordinary path in $N_4$ from $X$ to $X[T]$ of length at most $9$, the path uses exactly $4$ positive right products, $2$ inversions on the same row, and $q\in\{2,3\}$ conjugations, and its bare Nielsen word $W\in\{A,B,J_1,J_2\}^6$ is either one of the six cyclic rotations of $W_0=ABJ_1BAJ_1$ or one of the six cyclic rotations of $BAJ_2ABJ_2$.
\end{lemma}

\begin{proof}
Let the path use $p$ products, $\iota$ inversions, and $q$ conjugations, with $p+\iota+q\le 9$. By Corollary~\ref{cor:product-lower}, $p\ge 4$ and $p$ is even. Because $\det E_A=\det E_B=+1$ and $\det E_{J_i}=-1$ while $H_L=I_2$, $\iota$ is even; moreover $\iota\ne 0$ because any nonempty product of $E_A=\mat{1}{1}{0}{1}$ and $E_B=\mat{1}{0}{1}{1}$ has nonnegative entries summing to at least $2+p>2=\text{sum}(I_2)$. In~\eqref{eq:projector-sum} for $Z=T=\mat{23}{6}{6}{17}$, $q=0$ is impossible since $T$ is nonscalar, and $q=1$ would write $T=\rho I_2+k_1 P$ for a rank-one idempotent $P$, giving integral eigenvalues $\rho,\rho+k_1$, whereas $T$ has characteristic polynomial $\lambda^2-40\lambda+355$ of non-square discriminant $40^2-4\cdot 355=180$. Thus $q\ge 2$. Together with $p\ge 4$ (even), $\iota\ge 2$ (even), and $p+\iota+q\le 9$, this forces $p=4$, $\iota=2$, and $q\in\{2,3\}$.

Both $E_{J_1}$ and $E_{J_2}$ conjugate $E_A$ to $E_A^{-1}$ and $E_B$ to $E_B^{-1}$, while $E_{J_i}^2=I_2$ and $E_{J_1}E_{J_2}=-I_2$. Moving the two inversion matrices to the right of $E_{M_6}\cdots E_{M_1}=I_2$ flips the signs of the shears lying between the two inversions and leaves the remaining shears positive, yielding $S_4S_3S_2S_1=E_{J_{c_2}}E_{J_{c_1}}\in\{\pm I_2\}$. A product of four signed elementary shears cannot equal $-I_2$: four alternating single shears give $\mat{1}{\alpha}{0}{1}\mat{1}{0}{\beta}{1}\mat{1}{\gamma}{0}{1}=\mat{-1}{0}{\delta}{-1}$, whose $(1,1)$-entry $1+\alpha\beta\in\{0,2\}$ cannot equal $-1$, while after a cyclic rotation any non-alternating word collapses to at most three runs, where one run has $(1,1)$-entry $+1$, two runs $\mat{1}{m}{0}{1}\mat{1}{0}{k}{1}$ have $(2,2)$-entry $+1$, and three runs $\mat{1}{m}{0}{1}\mat{1}{0}{k}{1}\mat{1}{l}{0}{1}$ with $k\ne 0$ have nonzero $(2,1)$-entry $k\ne 0$. Hence $c_1=c_2\in\{1,2\}$ and $S_4S_3S_2S_1=I_2$. Both recipients occur by the argument of Corollary~\ref{cor:product-lower}. A cyclically alternating product cannot give $I_2$ either, by the same $(1,1)$-entry test. Rotate the rest into two constant-type runs. The identity forces both run sums to vanish, so each type occurs once with each sign. Thus two positive shears ($A,B$) lie outside the two inversions and two negative shears ($B^{-1},A^{-1}$ in reversing cyclic order) lie between them. Notice that $BAJ_1ABJ_1$ is already the three-step cyclic rotation of $W_0=ABJ_1BAJ_1$, and $ABJ_2BAJ_2$ is the three-step cyclic rotation of $BAJ_2ABJ_2$, leaving the twelve stated words.
\end{proof}

\begin{lemma}[Cyclic-cut frame reduction and modular scalar window]\label{lem:cyclic-cut}
If an ordinary path of length at most $9$ in $N_4$ carries $X$ to $X[T]$, then there exists an ordinary path in $N_4$ with bare word $W_0=ABJ_1BAJ_1$ and exactly $q=3$ conjugations carrying $X$ to $X[Z]$ for some matrix $Z=\varepsilon Q_j^{-1}T'Q_j$, where $\varepsilon\in\{\pm 1\}$, $T'\in\{T,T^{\mathrm{ex}}\}$ with $T^{\mathrm{ex}}=\mat{17}{6}{6}{23}$, and $Q_j\in\GL_2(\Z)$ is the exponent matrix of the first $j$ letters of $W_0$ ($0\le j\le 5$). Moreover, the scalar $\rho\in\Z$ of Lemma~\ref{lem:simultaneous-decomp} for this path satisfies
\begin{equation}\label{eq:rho-window}
  5\le |\rho|\le 35,\qquad |\rho|\equiv 5\pmod 6,
\end{equation}
and the three conjugations occupy one gap of each projector type $P_0,P_1,P_2$.
\end{lemma}

\begin{proof}
First, if the given path's bare word lies in the $J_2$-orbit, apply the automorphism $\sigma\in\Aut(N_4)$ exchanging $x\leftrightarrow y$ (so $\sigma(c)=c^{-1}$, $\sigma(d)=e^{-1}$, $\sigma(e)=d^{-1}$) and interchange tuple entries $1\leftrightarrow 2$. This converts $(A,B,J_2)$ into $(B,A,J_1)$, fixes $X$, and sends $X[T]$ to $(\sigma(yd^6e^{17}),\allowbreak\sigma(xd^{23}e^6))=\allowbreak(xd^{-17}e^{-6},\allowbreak yd^{-6}e^{-23})=X[-T^{\mathrm{ex}}]$. Thus we may assume the bare word is $U_2U_1$, where $W_0=U_1U_2$ and $U_1$ is the length-$j$ prefix of $W_0$ ($0\le j\le 5$) with matrix $Q_j$, and the path runs $X\xrightarrow{\mathcal{P}_2}Y\xrightarrow{\mathcal{P}_1}X[\pm T']$. Since $E(U_2)Q_j=I_2$, the segment $\mathcal{P}_2$ has exponent matrix $H=Q_j^{-1}\in\GL_2(\Z)$. By Lemma~\ref{lem:central-translation}, appending $\mathcal{P}_2$ after $\mathcal{P}_1$ carries $X[\pm T']$ to $Y[\pm HT']$, so $\mathcal{P}_1$ followed by $\mathcal{P}_2$ has bare word $W_0$ and carries $Y$ to $Y[\pm HT']$ with the same number of conjugations. Because $N_4$ is free nilpotent and $\ab(Y)=H\in\GL_2(\Z)$, sending $X\mapsto Y$ defines an endomorphism $\psi\colon N_4\to N_4$ acting by $H$ on $L_1$, by $\det H\in\{\pm 1\}$ on $L_2$, and by $(\det H)H$ on $L_3$, an automorphism on each layer. Consequently $\psi$ is an automorphism (lift preimages layer by layer and detect a nontrivial kernel element on its first nonzero layer), satisfying $\psi(X[Z])=Y[(\det H)ZH]$. Applying $\psi^{-1}$ produces a path on $W_0$ from $X$ to $X[Z]$ with $Z=\pm(\det H)HT'H^{-1}=\varepsilon Q_j^{-1}T'Q_j$ ($\varepsilon\in\{\pm 1\}$).

Along $W_0=ABJ_1BAJ_1$, the seven gap exponent matrices $H_0,\dots,H_6$ are
\[
  I_2,\ \mat{1}{1}{0}{1},\ \mat{1}{1}{1}{2},\ \mat{-1}{-1}{1}{2},\ \mat{-1}{-1}{0}{1},\ \mat{-1}{0}{0}{1},\ I_2,
\]
so the first-row projectors $H_s^{-1}E_{11}H_s$ ($0\le s\le 6$) are $P_0,\allowbreak P_1,\allowbreak P_2,\allowbreak P_2,\allowbreak P_1,\allowbreak P_0,\allowbreak P_0$, and the second-row projectors are $H_s^{-1}E_{22}H_s=I_2-P_{\tau(s)}$ ($\tau(s)\in\{0,1,2\}$). By~\eqref{eq:matrix-coords}, every matrix $M\in\M_2(\Z)$ writes uniquely in the $\Z$-basis $(I_2,P_0,P_1,P_2)$ as $s_0 I_2+l_0 P_0+l_1 P_1+l_2 P_2$ (subtracting the second coordinate of~\eqref{eq:matrix-coords} from the first). Table~\ref{tab:cuts} lists $(l_0,l_1,l_2)/6$ for $Q_j^{-1}T'Q_j$ across $0\le j\le 5$ and $T'\in\{T,T^{\mathrm{ex}}\}$.

\begin{table}[ht]
\centering
\caption{Coordinates $(l_0,l_1,l_2)/6$ for the twelve cuts.}\label{tab:cuts}
\begin{tabular}{@{}crr@{\qquad\qquad}crr@{}}
\toprule
Cut $j$ & $T'=T$ & $T'=T^{\mathrm{ex}}$ & Cut $j$ & $T'=T$ & $T'=T^{\mathrm{ex}}$ \\
\midrule
$0$ & $(1,3,-1)$ & $(-1,3,-1)$ & $3$ & $(1,-3,1)$ & $(1,-3,-1)$ \\
$1$ & $(-1,3,-1)$ & $(-1,1,-1)$ & $4$ & $(1,-1,1)$ & $(1,-3,1)$ \\
$2$ & $(-1,3,1)$ & $(-1,3,-1)$ & $5$ & $(1,-3,1)$ & $(-1,-3,1)$ \\
\bottomrule
\end{tabular}
\end{table}

Every entry in Table~\ref{tab:cuts} is nonzero. Since a conjugation on row $1$ in a type-$m$ gap contributes $k_m P_m$ and on row $2$ contributes $k_m(I_2-P_m)=k_m I_2-k_m P_m$, matching $\varepsilon(l_0 P_0+l_1 P_1+l_2 P_2)$ in~\eqref{eq:projector-sum} with $q\le 3$ requires $q=3$, one slot of each type $m\in\{0,1,2\}$, and $|k_m|=|l_m|$ for each $m$. In particular, every $k_m$ is divisible by $6$, and $|k_0|+|k_1|+|k_2|=|l_0|+|l_1|+|l_2|\in\{18,30\}$. Because $T\equiv T^{\mathrm{ex}}\equiv 5I_2\pmod 6$ is scalar modulo $6$, we have $Z=\varepsilon Q_j^{-1}T'Q_j\equiv 5\varepsilon I_2\pmod 6$; reducing~\eqref{eq:projector-sum} modulo $6$ kills all three $k_m$ terms and gives $\rho\equiv 5\varepsilon\pmod 6$. Finally, since $\tr(H_{s_m}^{-1}E_{i_m i_m}H_{s_m})=1$, taking traces in~\eqref{eq:projector-sum} yields $40\varepsilon=\tr(Z)=2\rho+k_0+k_1+k_2$, so $\varepsilon\rho=20-\varepsilon(k_0+k_1+k_2)/2$. As $|k_0+k_1+k_2|\le 30$, we obtain $5\le \varepsilon\rho\le 35$. In particular $\varepsilon\rho>0$, so $|\rho|=\varepsilon\rho\in[5,35]$ and $|\rho|=\varepsilon\rho\equiv 5\varepsilon^2=5\pmod 6$.
\end{proof}

\begin{proposition}[Sharp ten-move ordinary lower bound]\label{prop:ordinary-lower}
In $N_4$, one has $d_{\mathrm{ord}}^{N_4}(X[-T],X)=10$. Together with Propositions~\ref{prop:general-upper}, \ref{prop:ordinary-upper}, \ref{prop:small-class}, \ref{prop:free-witness}, and~\ref{prop:general-lower} and Corollary~\ref{cor:product-lower}, this proves Theorem~\ref{thm:sharp-costs}.
\end{proposition}

\begin{proof}
Suppose $d_{\mathrm{ord}}^{N_4}(X[-T],X)\le 9$, and pass to the standardized $W_0$-path of Lemma~\ref{lem:cyclic-cut}. With $z=xy$, the seven bare pairs $V^{(0)},\dots,V^{(6)}$ along $W_0=ABJ_1BAJ_1$ are
\[
  (x,y),\ (z,y),\ (z,yz),\ (z^{-1},yz),\ (z^{-1},y),\ (y^{-1}x^{-1}y,y),\ (y^{-1}xy,y),
\]
and $p=y^{-1}$. Absorbing signs into integer exponents:
\begin{itemize}
\item the type-$1$ slot (gap $1$ or $4$) uses a power $g^j$ with $g\in\{y,xy\}$;
\item the type-$2$ slot (gap $2$ or $3$) uses a power $h^t$ with $h\in\{xy,yxy\}$;
\item the type-$0$ slot lies either in gap $0$, contributing $f^i$ ($f\in\{x,y\}$) at the start of~\eqref{eq:donor-product}, or in gap $5$ or $6$ (after both the type-$1$ and type-$2$ slots), contributing $(y^{-1}fy)^i$ immediately before $p=y^{-1}$.
\end{itemize}
In the latter case, $(y^{-1}fy)^i y^{-1}=y^{-1}f^i$, so the left-hand side of~\eqref{eq:donor-product} has the form $(uy^{-1})f^i$ with $u\in\{g^jh^t,h^tg^j\}$. Because $(uy^{-1})f^i\equiv c^\rho\pmod{\gamma_3(F_2)}$ lies in the centre $Z(N_3)$, conjugating it in $N_3$ by $f^i$ gives $f^i(uy^{-1})=(uy^{-1})f^i\equiv c^\rho$. Thus in every case~\eqref{eq:donor-product} requires
\begin{equation}\label{eq:two-orders}
  f^i g^j h^t y^{-1}\equiv c^\rho \ \text{ or }\ f^i h^t g^j y^{-1}\equiv c^\rho \pmod{\gamma_3(F_2)}
\end{equation}
for some $f\in\{x,y\}$, $g\in\{xy,y\}$, $h\in\{xy,yxy\}$, and $i,j,t\in\Z$.

In the coordinates $(a,b,u)\leftrightarrow x^a y^b c^u$ of $N_3$, since $y^b x^r=c^{-br}x^r y^b$, the group law and power formula (valid for all $t\in\Z$) are
\begin{equation}\label{eq:heisenberg-law}
\begin{split}
  (a,b,u)(a',b',u') &= (a+a',\,b+b',\,u+u'-ba'),\\
  (a,b,u)^t &= \bigl(ta,\,tb,\,tu-ab\,B(t)\bigr),
\end{split}
\end{equation}
where $B(t)=t(t-1)/2\in\Z_{\ge 0}$. Here $x=(1,0,0)$, $y=(0,1,0)$, $xy=(1,1,0)$ with $(xy)^m=(m,m,-B(m))$, and $yxy=(1,2,-1)$ with $(yxy)^t=(t,2t,-t-2B(t))=(t,2t,-t^2)$, while right multiplication by $y^{-1}=(0,-1,0)$ subtracts $1$ from the second coordinate without altering the third. Vanishing of the first two coordinates of~\eqref{eq:two-orders} determines $(i,j)$ in terms of $t$ (or fixes $t=0$ when $f=g=y$), and~\eqref{eq:heisenberg-law} yields the complete list of central exponents $\rho$ in Table~\ref{tab:quadratics}.

\begin{table}[ht]
\centering
\caption{All central exponents $\rho$ arising from~\eqref{eq:two-orders} with vanishing degree-one coordinates ($B(t)=t(t-1)/2$).}\label{tab:quadratics}
\begin{tabular}{@{}lllrrr@{}}
\toprule
$f$ & $g$ & $h$ & Degree-one relations & $\rho$ ($f^i g^j h^t y^{-1}$) & $\rho$ ($f^i h^t g^j y^{-1}$) \\
\midrule
$x$ & $xy$ & $xy$ & $i=-1,\ j=1-t$ & $0$ & $0$ \\
$x$ & $xy$ & $yxy$ & $i=t-1,\ j=1-2t$ & $-t^2$ & $2B(t)$ \\
$x$ & $y$ & $xy$ & $i=-t,\ j=1-t$ & $B(t)$ & $-B(t)$ \\
$x$ & $y$ & $yxy$ & $i=-t,\ j=1-2t$ & $2B(t)$ & $-t^2$ \\
$y$ & $xy$ & $xy$ & $i=1,\ j=-t$ & $0$ & $0$ \\
$y$ & $xy$ & $yxy$ & $i=1-t,\ j=-t$ & $-B(t+1)$ & $B(t)$ \\
$y$ & $y$ & $xy\text{ or }yxy$ & $t=0,\ i+j=1$ & $0$ & $0$ \\
\bottomrule
\end{tabular}
\end{table}

Since $B(m)=m(m-1)/2\ge 0$ and $2B(t)=t(t-1)\ge 0$ for every integer, the absolute value $|\rho|$ in every cell of Table~\ref{tab:quadratics} belongs to $\{0,\,t^2,\,B(t),\,B(t+1),\,2B(t)\}$. Modulo $3$, squares satisfy $t^2\equiv 0,1\pmod 3$ and $2B(m)=m(m-1)\equiv 0,2\pmod 3$, whence $B(m)\equiv 0,1\pmod 3$; thus none of $0,t^2,B(t),B(t+1)$ is ever congruent to $2\pmod 3$, whereas $5\equiv 2\pmod 3$. Meanwhile $2B(t)$ is always even, whereas $5$ is odd. Consequently $|\rho|\equiv 5\pmod 6$ has no integer solution, contradicting~\eqref{eq:rho-window}.

For every $m\ge 4$, any path in $N_{2,m}$ or $\widehat{F}_2$ from the image of $(r,s)$ to $X$ projects via $\pi_{m,4}$ or $\pi_4$ to a path in $N_4$ from $X[-T]$ to $X$ of no greater cost, so the lower bounds $(6,10,4)$ carry over to every $N_{2,m}$ ($m\ge 4$), to $\widehat{F}_2$, and to $F_2$, matching the upper bounds of Propositions~\ref{prop:general-upper}, \ref{prop:ordinary-upper}, and~\ref{prop:free-witness}.
\end{proof}

\begin{remark}[A common local path in class three]\label{rem:local-global}
The sign information over $\Z$ in the preceding proof is essential. For instance, on $W_0$ use gaps $0,1,2$ and conjugate row $i$ by $u_j^h c^k$, where $u_j$ is the other current row. For rows $(2,1,2)$ take $h=(-t,1-t,t)$ and $k=(-6,18,6)$. Equations~\eqref{eq:donor-product}--\eqref{eq:projector-sum} give the condition $B(t)=11$ for $X[T]$, satisfied modulo $8$ at $t=3$. For rows $(2,2,1)$ take $h=(t-1,1-2t,t)$ and $k=(-6,-18,-6)$. This gives $-t^2=35$, satisfied modulo $27$ at $t=-10$. Both solutions lift to the respective prime powers. For the first, $B(t+2^{m+1})-B(t)\equiv 2^m\bmod 2^{m+1}$ for $m\ge3$. For the second, $2t$ is a unit modulo $3$.

In fact a \emph{single} pattern works at both primes. Use $J_1BAJ_1AB$. In chronological order the gap, row and exponent data are
\[
 (s,i,h,k)=(0,1,t,6),\quad (4,2,t-1,6),\quad (5,2,1-2t,-18).
\]
To check sufficiency, run the induction of Lemma~\ref{lem:simultaneous-decomp} forward. Each prescribed $u_j^h c^k$ contributes the bare donor to power $h$ to the common conjugator and coefficient $k$ to the corresponding projector. The bare endpoint is conjugation by $p=xy^{-1}$. By~\eqref{eq:heisenberg-law},
\[
 y^t(xy^{-1}x)^{t-1}(xy^{-1}xyx^{-1})^{1-2t}p
 \equiv c^{-t^2} \pmod{\gamma_3(F_2)}.
\]
The weighted projector sum is
\[
 6E_{11}+6\mat{-1}{1}{-2}{2}-18\mat{0}{0}{-1}{1}
 =\mat{0}{6}{6}{-6}=T-23I_2.
\]
Thus the path from $X$ ends at $X[T-(t^2+23)I_2]$. Freeze the conjugators at their computed values. By Lemma~\ref{lem:central-translation} the same moves from $X[-T]$ end at $X[-(t^2+23)I_2]$.

Now $-23\equiv1\bmod 8$ and $-23\equiv1\bmod 3$. For $m\ge3$ changing an odd root modulo $2^m$ by $2^{m-1}$ toggles the next bit of its square. At $3$ add a multiple of $3^m$ to a root modulo $3^m$ using the unit derivative. The Chinese remainder theorem gives an integer $t$ with $t^2+23$ divisible by any prescribed $2^a3^b$. This gives a path of length at most nine in every class-at-most-three quotient where the orders of $d,e$ divide $2^a3^b$, including the corresponding finite $2$- and $3$-group quotients and their joint images. Over $\Z$ the equation $t^2=-23$ has no solution. The integral obstruction for all patterns was proved above.
\end{remark}

\section{Tower coherence, word lifts, and free-cost divergence}\label{sec:lifting}

We next clarify how solutions across the finite levels $N_{n,m}$ fit together in the inverse limit, state the exact word-length criterion for descending to $F_n$, and prove Theorem~\ref{thm:nonlift}.

For a fixed normalized tuple $R\in(\widehat{F}_n)^n$ and $m\ge 2$, let $S_m^{\mathrm{gen}}(R)\subseteq(N_{n,m})^{n^2}$ denote the set of commutator parameter lists $(u_{i,j})_{1\le i,j\le n}$ in $N_{n,m}$ for which the $n$-block move sequence~\eqref{eq:row-correction} carries $\pi_m(R)$ to $X$ in $N_{n,m}$. Similarly, when $n=2$, let $S_m^{\mathrm{ord}}(R)\subseteq(N_{2,m})^4$ denote the set of four-tuples $(g_1,g_2,g_3,g_4)$ in $N_{2,m}$ for which~\eqref{eq:ten-tape} carries $\pi_m(R)$ to $X$ in $N_{2,m}$.

\begin{proposition}[One-step stabilization of projected solution sets]\label{prop:stabilization}
For every $n\ge 2$, every normalized $R\in(\widehat{F}_n)^n$, and every $m\ge 2$, one has
\begin{equation}\label{eq:one-step-gen}
  \im\bigl(S_{m+1}^{\mathrm{gen}}(R)\to S_m^{\mathrm{gen}}(R)\bigr)=\im\Bigl(\varprojlim_{j\ge 2} S_j^{\mathrm{gen}}(R)\to S_m^{\mathrm{gen}}(R)\Bigr),
\end{equation}
and for $n=2$ one likewise has
\begin{equation}\label{eq:one-step-ord}
  \im\bigl(S_{m+1}^{\mathrm{ord}}(R)\to S_m^{\mathrm{ord}}(R)\bigr)=\im\Bigl(\varprojlim_{j\ge 2} S_j^{\mathrm{ord}}(R)\to S_m^{\mathrm{ord}}(R)\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
In both equations the right-hand side is trivially contained in the left-hand side. Conversely, let $U^{(m+1)}=(u_{i,j}^{(m+1)})\in S_{m+1}^{\mathrm{gen}}(R)$. Because block $i$ in~\eqref{eq:row-correction} modifies only entry $i$ and no later block touches entry $i$, membership in $S_{m+1}^{\mathrm{gen}}(R)$ means that block $i$ already produces $\pi_{m+1}(x_i)$ in $N_{n,m+1}$ for each $i=1,\dots,n$. Lift $u_{i,j}^{(m+1)}$ to words $\tilde{u}_{i,j}^{(m+1)}\in F_n$. Proceeding through $i=1,\dots,n$ in order inside $N_{n,m+2}$, once entries $1,\dots,i-1$ have been corrected to $\pi_{m+2}(x_1),\dots,\pi_{m+2}(x_{i-1})$, their projections to $N_{n,m+1}$ agree with $\pi_{m+1}(x_1),\dots,\pi_{m+1}(x_{i-1})$, so block $i$ with $\tilde{u}_{i,*}^{(m+1)}$ still projects to $\pi_{m+1}(x_i)$ in $N_{n,m+1}$ and differs from $\pi_{m+2}(x_i)$ by an element of $L_{m+1}\subseteq Z(N_{n,m+2})$. As in Lemma~\ref{lem:stroud}, right-multiplying $\tilde{u}_{i,j}^{(m+1)}$ by suitable elements of $\gamma_m(F_n)$ yields a solution in $S_{m+2}^{\mathrm{gen}}(R)$ having the same projection to $N_{n,m}$ as $U^{(m+1)}$. Iterating across $k=m+2,m+3,\dots$ modifies parameters only in $\gamma_{k-2}(F_n)\subseteq\gamma_m(F_n)$ when passing from level $k-1$ to $k$, yielding an element of $\varprojlim_{j\ge 2}S_j^{\mathrm{gen}}(R)$ with the prescribed image in $S_m^{\mathrm{gen}}(R)$. For~\eqref{eq:one-step-ord} use the same iteration. The four projectors of Proposition~\ref{prop:ordinary-upper} and Lemma~\ref{lem:transfer} correct both endpoint rows at once. At each transition to level $k$ the parameters stay fixed at level $k-2$, so their eventual projections define compatible solutions.
\end{proof}

\begin{example}[Non-surjectivity of $S_{m+1}\to S_m$]\label{ex:delay-necessary}
The image in~\eqref{eq:one-step-gen} can be a proper subset of $S_m^{\mathrm{gen}}(R)$: arbitrary level-$m$ solutions need not lift without altering their level-$m$ projections. Take $n=2$, $m=2$, and $R=(x[x,y],y)$. Since $\pi_2(R)=(x,y)$, the trivial parameter tuple $u_{i,j}=(1)$ belongs to $S_2^{\mathrm{gen}}(R)$. However, any lift of $u_{1,1}=u_{1,2}=1\in N_{2,2}$ to $N_{2,3}$ lies in $\gamma_2(N_{2,3})=Z(N_{2,3})$, so $[u_{1,1},r_1]=[u_{1,2},r_2]=1$ in $N_{2,3}$ and block~$1$ leaves entry~$1$ equal to $x[x,y]\ne x$ in $N_{2,3}$. Thus $(1)_{i,j}\in S_2^{\mathrm{gen}}(R)\setminus\im(S_3^{\mathrm{gen}}(R)\to S_2^{\mathrm{gen}}(R))$. For the ordinary pattern take $R=X$ and all four conjugators trivial at level two. All lifts to level three are central there, so the bare endpoint $(\cc{y^{-1}}{x},y)=(xc,y)$ persists.
\end{example}

\begin{corollary}[Nilpotent and pro-$p$ images without compactness]\label{cor:prop-quotients}
Let $R\in F_n^n$ ($n\ge 2$) be normalized.
\begin{enumerate}
\item For every nilpotent group $Q$ and every homomorphism $\varphi\colon F_n\to Q$, one has $d_{\mathrm{gen}}^Q(\varphi(R),\varphi(X))\le n(2n-1)$, and when $n=2$ also $d_{\mathrm{ord}}^Q(\varphi(R),\varphi(X))\le 10$ and $d_{\mathrm{prod}}^Q(\varphi(R),\varphi(X))\le 4$.
\item For every prime $p$, let $F_{n,\hat{p}}$ be the free pro-$p$ completion of $F_n$ and $\iota_p\colon\widehat{F}_n\to F_{n,\hat{p}}$ the canonical homomorphism induced by mapping $N_{n,m}$ to all finite $p$-group quotients of class at most $m-1$. Applying $\iota_p$ to a single coherent parameter tuple in $\widehat{F}_n$ yields $d_{\mathrm{gen}}^{F_{n,\hat{p}}}(\iota_p(R),\iota_p(X))\le n(2n-1)$ simultaneously for all primes $p$, and the corresponding ordinary pattern gives the additional upper bounds $10$ and $4$ for ordinary and product cost in rank two, again with one parameter list for all primes.
\end{enumerate}
\end{corollary}

\begin{proof}
Choose $m\ge2$ with $\gamma_m(Q)=1$. Then $\varphi$ factors through $N_{n,m}$, proving~(1). For a nontrivial finite $p$-group, the class equation gives nontrivial centre, so induction on the order after factoring out the centre gives nilpotence. Since every continuous finite quotient of $F_{n,\hat{p}}$ is a finite $p$-group and therefore nilpotent of some finite class $m-1$, the inverse system defining $F_{n,\hat{p}}$ receives a compatible family of homomorphisms from $\widehat{F}_n$, inducing $\iota_p$ and carrying move sequences in $\widehat{F}_n$ directly to $F_{n,\hat{p}}$.
\end{proof}

\begin{proposition}[Bounded-word lifting criterion]\label{prop:lifting-criterion}
Fix $n\ge 2$, a tuple $R\in F_n^n$, an integer budget $b\ge 0$, and a cost model $d_\bullet\in\{d_{\mathrm{gen}},d_{\mathrm{ord}}\}$. One has $d_\bullet^{F_n}(R,X)\le b$ if and only if there exist a constant $M\ge 0$ and infinitely many depths $2\le m_1<m_2<\cdots$ such that $\pi_{m_r}(R)$ reaches $X$ in $N_{n,m_r}$ in at most $b$ moves of type $d_\bullet$ whose conjugators admit word representatives in $F_n$ of reduced length at most $M$.
\end{proposition}

\begin{proof}
Necessity is immediate by projecting a fixed $F_n$-path of length at most $b$ to every $N_{n,m}$ and taking $M$ to be the maximum reduced length of its conjugators (zero for an empty list). Conversely, over the finite alphabet $\{x_1^{\pm 1},\dots,x_n^{\pm 1}\}$, there are only finitely many reduced words of length at most $M$, hence only finitely many $F_n$-move sequences of length at most $b$ using conjugators of length at most $M$. One fixed $F_n$-move sequence therefore succeeds modulo $\gamma_{m_r}(F_n)$ for infinitely many $m_r$. Relabel this subsequence. If $(w_1,\dots,w_n)\in F_n^n$ is its endpoint in $F_n$, then $w_ix_i^{-1}\in\bigcap_{r\ge 1}\gamma_{m_r}(F_n)=\bigcap_{m\ge 1}\gamma_m(F_n)$ for each $i$. By Magnus's residual nilpotence theorem~\cite[\S2, Satz~I, p.~263 and Satz~III, p.~265]{Magnus1935}, $\bigcap_{m\ge 1}\gamma_m(F_n)=\{1\}$: indeed, under $x_j\mapsto 1+X_j$ in $\Z\langle\!\langle X_1,\dots,X_n\rangle\!\rangle$, $\gamma_m(F_n)$ maps into $1+(X_1,\dots,X_n)^m$, whereas any nonempty reduced word $x_{i_1}^{a_1}\cdots x_{i_\ell}^{a_\ell}$ ($i_s\ne i_{s+1}$, $a_s\in\Z\setminus\{0\}$) has coefficient $\prod_{s=1}^\ell a_s\ne 0$ at $X_{i_1}\cdots X_{i_\ell}$ because $(1+X_j)^{a_s}=1+a_s X_j+O(X_j^2)$ and no factor can contribute degree $2$ or higher to a degree-$\ell$ monomial with no equal adjacent letters. Thus $w_i=x_i$ for all $i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonlift}]
Let $(r,s)\in F_2^2$ be the witness of Proposition~\ref{prop:free-witness} and $w=[[[s,x],x],x]$. Because $\ncl{s}_{F_2}$ is normal in $F_2$, we have $[s,x]=s(\cc{x}{(s^{-1})})\in\ncl{s}_{F_2}$ and inductively $[[[s,x],x],x]\in\ncl{s}_{F_2}$, so $w^k\in\ncl{s}_{F_2}$ for every $k\ge 0$. By Lemma~\ref{lem:fixed-donor}(2), finitely many ordinary moves carry $R_k=(rw^k,s)$ to $(r,s)$, and Proposition~\ref{prop:free-witness}(1) carries $(r,s)$ to $X$ in $10$ ordinary moves; hence $R_k$ is ordinarily trivial in $F_2$. Writing $w^{-k}$ as a product of signed conjugates of $s$ and using Proposition~\ref{prop:free-witness}(2) also gives a finite general path. Since $w\in\gamma_4(F_2)$, we have $\ab(R_k)=\ab(r,s)=I_2$ and $\pi_4(R_k)=\pi_4(r,s)=X[-T]$ in $N_4$. Consequently Propositions~\ref{prop:general-upper} and~\ref{prop:ordinary-upper} furnish the upper bounds $(6,10,4)$ on $R_k$ in every $N_{2,m}$ ($m\ge 4$) and in $\widehat{F}_2$, while projection to $N_4$ furnishes the matching lower bounds $(6,10,4)$ by Propositions~\ref{prop:general-lower} and~\ref{prop:ordinary-lower} and Corollary~\ref{cor:product-lower}, proving~\eqref{eq:simultaneous-extremal}.

To show that $w\ne 1$, expand $s=1+X_2+O(2)$ and $x=1+X_1$ in $\Z\langle\!\langle X_1,X_2\rangle\!\rangle$:
\[
  w-1=X_2X_1^3-3X_1X_2X_1^2+3X_1^2X_2X_1-X_1^3X_2+O(5)\ne 0,
\]
so $w\in\gamma_4(F_2)\setminus\gamma_5(F_2)$. Write $w=\cc{g}{v}$ where $v$ is cyclically reduced; because $v\in\gamma_4(F_2)\setminus\{1\}$, its reduced length $\ell=|v|$ satisfies $\ell\ge 2$ (direct reduction gives $\ell=752$), and $v$ involves both $x^{\pm 1}$ and $y^{\pm 1}$ since $\ab(v)=(0,0)$.

Using the Brooks count~\cite{Brooks1981} in the overlapping convention of~\cite[p.~18, Remark~4.5]{CalegariMaher2015}, for any reduced word $a\in F_2$ let $q(a)\in\Z$ be the number of contiguous length-$\ell$ subwords of $a$ equal to $v$ minus the number equal to $v^{-1}$, counting overlaps. Clearly $q(a^{-1})=-q(a)$. When $ab$ is reduced without cancellation, at most $\ell-1$ length-$\ell$ subwords straddle the junction, so $|q(ab)-q(a)-q(b)|\le \ell-1$. For general $a,b\in F_2$, write $a=a_0u$ and $b=u^{-1}b_0$ as reduced concatenations with $a_0b_0$ reduced; adding the three reduced-join bounds and using $q(u)+q(u^{-1})=0$ gives
\begin{equation}\label{eq:brooks-defect}
  |q(ab)-q(a)-q(b)|\le 3(\ell-1)=D,\qquad |q(\cc{h}{a})-q(a)|\le 2D\qquad (a,b,h\in F_2).
\end{equation}

No cyclic rotation of $v=a_0\cdots a_{\ell-1}$ can equal $v^{-1}=a_{\ell-1}^{-1}\cdots a_0^{-1}$: otherwise $a_{\tau(m)}=a_m^{-1}$ on $\Z/\ell\Z$ for the reflection $\tau(m)\equiv r+\ell-1-m\pmod\ell$, which either fixes a point $m$ (forcing $a_m=a_m^{-1}$, impossible) or transposes an adjacent pair $m,m+1$ (forcing $a_{m+1}=a_m^{-1}$, contradicting cyclic reduction of $v$). Since $v$ is cyclically reduced, $v^m$ ($m\ge 1$) is reduced without cancellation and every length-$\ell$ subword of $v^m$ is a cyclic rotation of $v$; hence $v^{-1}$ occurs zero times in $v^m$ while $v$ occurs at least $m$ times, giving $q(v^m)\ge m$.

To render conjugations and inversions completely cost-free, homogenize $q$ dyadically: for $a\in F_2$ and $s\ge 0$, set $\tilde{q}_s(a)=2^{-s}q(a^{2^s})$. For $s\ge1$, by~\eqref{eq:brooks-defect}, $|\tilde{q}_s(a)-\tilde{q}_{s-1}(a)|=2^{-s}|q(a^{2^{s-1}}a^{2^{s-1}})-2q(a^{2^{s-1}})|\le 2^{-s}D$, so $\bar{q}(a)=\lim_{s\to\infty}\tilde{q}_s(a)\in\R$ exists and satisfies $|\bar{q}(a)-q(a)|\le\sum_{s=1}^\infty 2^{-s}D=D$. Consequently, for all $a,b,h\in F_2$,
\begin{equation}\label{eq:homog-props}
  \bar{q}(a^{-1})=-\bar{q}(a),\qquad \bar{q}(\cc{h}{a})=\bar{q}(a),\qquad |\bar{q}(ab)-\bar{q}(a)-\bar{q}(b)|\le 4D.
\end{equation}
Indeed, inversion negates every term, the conjugation error is bounded by $2D/2^s$ by~\eqref{eq:brooks-defect} applied to $a^{2^s}$, and the defect bound adds three approximation errors to $D$. Because $v$ contains both $x^{\pm 1}$ and $y^{\pm 1}$, we have $q(x^{2^s})=q(y^{2^s})=0$ for all $s\ge 0$, so $\bar{q}(x)=\bar{q}(y)=0$. For $k\ge 1$, conjugation invariance of $\bar{q}$ and $q(v^{k2^s})\ge k2^s$ give $\bar{q}(w^k)=\bar{q}(\cc{g}{(v^k)})=\bar{q}(v^k)=\lim_{s\to\infty}2^{-s}q(v^{k2^s})\ge k$. Combining $|\bar{q}(rw^k)-q(rw^k)|\le D$ with $q(rw^k)\ge q(r)+q(w^k)-D\ge q(r)+k-3D$ yields
\[
  \bar{q}(rw^k)\ge k-|q(r)|-4D.
\]
Now read any ordinary move sequence from $R_k$ to $(x,y)$ with $p$ positive right products backwards from $(x,y)$ to $R_k$. At $(x,y)$ we have $M_0=\max(|\bar{q}(x)|,|\bar{q}(y)|)=0$. By~\eqref{eq:homog-props}, backward row conjugations and row inversions leave $\max(|\bar{q}(u_1)|,|\bar{q}(u_2)|)$ unchanged, whereas each backward product $u_i\mapsto u_iu_j^{-1}$ replaces the maximum $M$ by at most $2M+4D$. Induction over $p$ products gives $\bar{q}(rw^k)\le 4D(2^p-1)=4D\cdot 2^p-4D$, whence $k-|q(r)|\le 4D\cdot 2^p$. Taking base-$2$ logarithms for $k>|q(r)|$ and noting $d_{\mathrm{prod}}^{F_2}(R_k,X)\le d_{\mathrm{gen}}^{F_2}(R_k,X)$ and $d_{\mathrm{prod}}^{F_2}(R_k,X)\le d_{\mathrm{ord}}^{F_2}(R_k,X)$ proves~\eqref{eq:free-divergence}. (Since $|r|=279<752=\ell$, $r$ contains no length-$\ell$ subword, so in fact $q(r)=0$ and $4D=9012$.)
\end{proof}

Finally, we record an explicit normalized pair demonstrating that unimodularity and uniform bounded-cost solvability across the entire lower central tower do not even force normal generation in $F_2$.

\begin{proposition}[Normalized non-normally-generating pair with perfect quotient]\label{prop:a5-example}
Consider in $F_2$ the pair $R_{\mathrm{bad}}=(x^2y^{-3},(xy^{-1})^5y^{-3})$, which has $\ab(R_{\mathrm{bad}})=\mat{2}{-3}{5}{-8}$ of determinant $-1$, and let $R_{\mathrm{norm}}\in F_2^2$ be a normalized pair obtained from $R_{\mathrm{bad}}$ by ordinary row reduction (Proposition~\ref{prop:normalization}\textup{(1)}). Then $\pi_m(R_{\mathrm{norm}})$ reaches $X=(x,y)$ in $N_{2,m}$ for every $m\ge 2$ and in $\widehat{F}_2$ within $(6,10,4)$ moves under $(d_{\mathrm{gen}},d_{\mathrm{ord}},d_{\mathrm{prod}})$, yet $F_2/\ncl{R_{\mathrm{norm}}}_{F_2}$ maps onto the alternating group $A_5$; in particular $R_{\mathrm{norm}}$ cannot reach a free basis in $F_2$ even after arbitrary generator--relator stabilizations.
\end{proposition}

\begin{proof}
Because $\ab(R_{\mathrm{norm}})=I_2$, Propositions~\ref{prop:general-upper} and~\ref{prop:ordinary-upper} establish the stated $(6,10,4)$ upper bounds in $\widehat{F}_2$ and in every $N_{2,m}$. Ordinary moves preserve normal closures in $F_2$, so $\ncl{R_{\mathrm{norm}}}_{F_2}=\ncl{R_{\mathrm{bad}}}_{F_2}$. Define $\varphi\colon F_2\to A_5$ by sending $x\mapsto\alpha=(1\,2)(3\,4)$ and $y\mapsto\beta=(1\,3\,5)$. Then $\alpha^2=1$ and $\beta^3=1$, while $\alpha\beta^{-1}=(1\,5\,4\,3\,2)$ (applying the rightmost factor first, or $(1\,2\,5\,3\,4)$ applying the leftmost first) is a $5$-cycle of order $5$. Thus $\varphi(x^2y^{-3})=1$ and $\varphi((xy^{-1})^5y^{-3})=1$, and $\operatorname{im}\varphi=\langle\alpha,\beta\rangle$ has order divisible by $\operatorname{lcm}(2,3,5)=30$; since $A_5$ has no subgroup of index $2$ (it is generated by $3$-cycles), $\varphi$ surjects onto $A_5$. Stabilizing by fresh generator--relator pairs $(z_j,z_j)$ preserves the quotient $F_2/\ncl{R_{\mathrm{norm}}}_{F_2}\twoheadrightarrow A_5\ne\{1\}$, preventing reachability of any free basis.
\end{proof}

\section{Product costs beyond nilpotent groups}\label{sec:fittings}

\subsection*{The prescribed endpoint}
Let $G=\langle a,b\rangle$. We seek a path from an ordered pair
$(r,s)$ to exactly $(a,b)$, assuming
\begin{equation}\label{eq:prescribed}
                 rG'=aG',\qquad sG'=bG'.
\end{equation}
The source need not generate as a subgroup. In a soluble group its
normal closure is $G$, since the quotient by that closure is both
perfect and soluble. Generation by the target matters. For example
in $S_3$ the pair $(1,1)$ has the same residues as $((123),1)$
and cannot move to it.

We use only $d_{\mathrm{prod}}$ of Definition~\ref{def:conventions}.
Each positive right product costs one. Conjugating and inverting either
stored entry costs nothing. One may therefore use a signed conjugate
of the donor and restore it at the price of one product. No row exchange
is free. For a unimodular free input one may first choose an integral
row reduction (Proposition~\ref{prop:normalization}) and add its
products to the following bounds. This gives an upper bound on the
total, without asserting additivity of minima. Even in $C_m^2$ a shear
of size $j>0$ with $m>2j$ requires at least $\log_2 j$ products to
undo. Read backwards from the basis, the largest absolute integer
coefficient at most doubles per product and must reach at least $j$.

For a nilpotent $G$ the four-product bound already follows from
Corollary~\ref{cor:prop-quotients}. Under $F_2\twoheadrightarrow G$
sending the basis to $(a,b)$, lift $a^{-1}r,b^{-1}s$ to $F_2'$ to
obtain normalized free representatives. The corollary also controls
the general and directed ordinary costs and gives compatible pro-$p$
paths. Choosing representatives does not lift a solution to the free
group (Theorem~\ref{thm:nonlift} and Proposition~\ref{prop:a5-example}).

For finite soluble groups the qualitative assertion is already
\cite[Proposition~5.11, p.~14]{BKM2003}. For soluble groups of rank
two see \cite[Propositions~2.1--2.2, p.~10, $k=1$]{Guyot2018}.
The cyclic case is immediate. The $2n-1$ recalcitrance estimates of
Burns and Oancea, as recorded in \cite[p.~7, citing Theorems~2.1
and~3.1 of its reference~8]{Guyot2018}, concern finite groups of rank
$n$ greater than the rank of the abelianization, or finitely generated
soluble groups of rank $n$ with coessential abelianization. They allow
a whole normal-closure multiplier and aim at some generating tuple.

Compare also the decomposition for nilpotent normal subgroups attributed
to Hartley in \cite[Lemma~2.1]{Alizadeh2008} and the finite commutator
bounds of \cite[Theorems~1.2--1.3]{NS2012}. In particular, for finite
soluble $G$ one can take the normal subgroup there to be $G$ itself
and use the symmetric set of source entries and their inverses, which
generates modulo $G'$. Such a factorization may reuse the original
entries. After a product the old recipient is no longer independently
available as a donor.

\begin{theorem}
Let\label{thm:fitting-cost} $G=\langle a,b\rangle$ and assume~\eqref{eq:prescribed}.
The product cost from $(r,s)$ to $(a,b)$ is at most four if $G$ is
metabelian or if the normal closure of either target entry is nilpotent.
Both bounds are sharp and allow infinite groups. If $G$ is finite soluble of
Fitting height $h\ge1$, the cost is at most $4+16(h-1)$. For the trivial
group it is zero.
\end{theorem}

Write $t$ for the recipient and $o$ for the other entry. A loop
\begin{equation}\label{eq:finite-loop}
             t\longmapsto [v,o]\,\cc{u}{t}
\end{equation}
can be performed with two products, as can its inverse
$t\mapsto\cc{u^{-1}}{([v,o]^{-1}t)}$. Indeed each left factor conjugate
to $o^{\pm1}$ can be moved past the recipient as a conjugate on the
right, by $zt=t\,\cc{t^{-1}}{z}$. All conjugators are arbitrary elements of the ambient group.
On any abelian normal section $M$ we use additive notation for the action,
so $[u,t]$ induces $(1-t)u$ for $u$ in the section. If $x,y$ generate
the acting group, $[M,G]=(1-x)M+(1-y)M$ by expanding
$1-xy=(1-x)y+(1-y)$ and treating inverses likewise.

\begin{proof}[Proof of the four-product bounds]
For $D=G'$ abelian the group $D/[D,G]$ is generated by the class of
$[a,b]$, since its normal closure in $G$ is $D$. In
\eqref{eq:finite-loop} on $r$ use $v=g a^j$ and $u\in D$, with $g\in D$.
The left change in $D$ is
\[
          [a^j,s]+(1-b)g+(1-a)u.
\]
Modulo $[D,G]$ the first term is $j[a,b]$. Choose $j$ first, then
$g,u$ to reach $a$ exactly. Interchange the roles with $a$ now fixed to reach $b$.

Suppose next $N=\ncl{a}$ is nilpotent, put $N_i=\gamma_i(N)$
and write $L_i=N_i/N_{i+1}$. Then $G=N\langle b\rangle$,
$G'\le N$, the image of $G'$ in $L_1$ is $(1-b)L_1$, and $L_1$ is
generated by the $b$-translates of $a$. Indeed all conjugates of
$a$ project to such translates, and killing $(1-b)L_1$ in $G/N_2$
makes the quotient abelian. Conversely all those differences are
commutators. Hence
\begin{equation}\label{eq:cyclic-layers}
             L_i=(1-b)L_i+[L_{i-1},a]\qquad(i\ge2).
\end{equation}
Indeed brackets with $L_1$ span $L_i$, and modulo $(1-b)L_i$ a
simultaneous translate of both arguments leaves a bracket unchanged.
Translate by $b^{-j}$ to replace $\cc{b^j}{a}$ by $a$ in the second
slot, then add the first slots using bilinearity.

Solve $a=\cc{k}{([g,s]r)}$ with $g,k\in N$. Start with $k=1$ and
choose $g$ modulo $N_2$ using the formula for the image of $G'$.
Given agreement modulo $N_i$, left changes of $g$ by $v\in N_i$
and of $k$ by $u\in N_{i-1}$ change the output in $L_i$ by
$(1-b)v+[u,a]$. Here the partially corrected output has image $a$
in $L_1$ and $N$ acts trivially on $L_i$. Thus it is the output
that supplies the bracket against $a$, even if $r=1$. Equation~\eqref{eq:cyclic-layers}
finishes the lift with the same two parameters. This costs one loop
with a final free conjugation. Solve $b=[k,a]\cc{g}{s}$ afresh.
The first layer again uses $g$ alone, and at each higher layer the same
increments contribute $(1-b)v+[u,a]$, since $[k,a]\in N_2$ and
$[N_{i-1},N_2]\le N_{i+1}$. Nilpotence terminates both
constructions. The argument with the other normal closure simply renames
the positions.

For sharpness one could use $N_{2,4}$ from Theorem~\ref{thm:sharp-costs}.
Here is a finite example as well. In the free associative algebra on
$X,Y$ over $\mathbb F_3$ kill $X^3,Y^3$ and all words of length four
or more. In its unit group take
\[
 a=1+X,\quad b=1+Y,\quad c=[a,b],\quad d=[c,a],\quad e=[c,b].
\]
The group $\langle a,b\rangle$ has class three. The leading terms of
$c,d,e$ are $XY-YX$, $2XYX-YXX-XXY$ and $XYY-2YXY+YYX$.
Collection gives $a^i b^j c^k d^l e^m$, as $d,e$ are central and
the brackets of $c$ with the generators are known. Each of the five
elements has order three. Comparing degrees one, two and three in turn
distinguishes these $3^5$ expressions. In particular the group is
metabelian. For $(ea,db)$ neither position can reach its target by
free moves alone. Inversion negates the leading degree-one term,
and a conjugator preserving $a$ through degree two must have $j=0$,
so can only introduce powers of $d$. For $b$ it can only introduce
powers of $e$. If both rows receive products and there are at most
three, some row receives just once. Until then the donor has coefficient
$\pm1$ on its own axis in degree one. The recipient acquires a nonzero
coefficient on that axis which persists up to sign. Thus four are
necessary. Two loops with $v=c^{-1},u=1$, first against $db$ and then
against $a$, suffice.
\end{proof}

\subsection*{Correcting a nilpotent kernel}
The following step handles the possible central error when one passes
through a nilpotent normal section. It also explains why no factor
depending on its nilpotency class or number of primes is needed.

\begin{lemma}\label{lem:fitting-step}
Let $G=\langle x,y\rangle$ be finite and $N$ normal nilpotent.
For each Sylow factor $N(p)$ of $N$ suppose a normal $p'$-subgroup
$K_p$ of $D=G/N$ has zero fixed submodule on $P_p=N(p)/N(p)'$.
Every ordered pair congruent to $(x,y)$ modulo $N$ reaches $(x,y)$
within sixteen products.
\end{lemma}

\begin{proof}
Put $B=N'$, $P=N/B$ and $C=B/[B,G]$. First work modulo $[B,G]$.
Here $C$ is central, $N$ has class at most two, and commutation induces
a $D$-invariant alternating bilinear pairing $\beta:P\times P\to C$
whose values generate $C$. We give the module calculation one prime
at a time. Kill the other Sylow factors of $N$ for this calculation
and write $P,K,C$ for $P_p,K_p,C_p$, with $C_p$ the $p$-primary
part of $C$. Pairings between distinct primes vanish.

Pass also to the quotient by the image of $B$ for the splitting
argument. We claim the resulting extension by $P$ over $D$ splits.
Restrict it to $K$. For a normalized section with
$\sigma(k)\sigma(l)=f(k,l)\sigma(kl)$, averaging
the cocycle identity in the last argument gives
$f(k,l)=t(k)+kt(l)-t(kl)$, with $t(k)$ the mean of $f(k,m)$ over
$m\in K$. Subtracting $t$ gives a complement over $K$. By the same
averaging a crossed homomorphism is $k\mapsto z-kz$, so all these
complements are conjugate by $P$. Since $K$ is normal, the normalizer
of one complement maps onto $D$, and its intersection with $P$ is
$P^K=0$. This gives the desired splitting. The averages use only
division by $|K|$, a unit at $p$.

Write $x=\xi x_0$, $y=\eta y_0$ modulo $B$ in this splitting, with
$x_0,y_0$ in the complement. Since $x,y$ generate, $\xi,\eta$ generate
$P$ \emph{as a $D$-module}. Indeed their module together with the
complement contains both generators. In $\Z_{(p)}[D]$ choose
$\kappa_x,\kappa_y$ with
\begin{equation}\label{eq:fitting-mean}
     \kappa_x(x-1)+\kappa_y(y-1)=1-|K|^{-1}\sum_{k\in K} k .
\end{equation}
This follows by expanding $uv-1=u(v-1)+(u-1)$. The right side acts
as the identity on $P$, since the mean projects onto $P^K$.
Conjugating the complement by $z\in P$ adds
$(x-1)z,(y-1)z$ to $\xi,\eta$. Take $z=-(\kappa_x\xi+\kappa_y\eta)$
so the new offsets, still module generators, satisfy $\kappa_x\xi+\kappa_y\eta=0$.

For $w=(w_x,w_y)\in P^2$ impose the cycle condition
\begin{equation}\label{eq:fitting-cycle}
                 (1-x)w_x+(1-y)w_y=0 .
\end{equation}
Return to the class-two calculation modulo $[B,G]$, still on this
prime. At lifts $(X,Y)$ of the same elements of $D$ the product
$V_{X,Y}(w)=[w_x,X][w_y,Y]$ with arbitrary lifts of $w$ belongs to
$C$ and is independent of the lifts of $w$. Its factors commute since
their images in $P$ are opposite. Thus one loop adds this central
element to either chosen row, using that row's parameter for the
free conjugation. Its \emph{inverse loop} subtracts the element.
These loops and their inverses commute with independent central
translations of the two entries. The identity
$[w,\xi x_0]=[w,x_0]\,\beta(xw,\xi)$ in multiplicative notation gives
\[
 V_{x,y}(w)-V_{x_0,y_0}(w)=\beta(xw_x,\xi)+\beta(yw_y,\eta).
\]
This difference ranges over all of $C$ on the current prime. Indeed
$\beta(p_1,\xi)+\beta(p_2,\eta)$ ranges over it, by module generation
and $\beta(\lambda u,v)=\beta(u,\lambda^* v)$, where $g^*=g^{-1}$
on group elements and the involution reverses products. Indeed,
expand the second argument of each bracket in the two module generators,
move the coefficients to the first slot and sum there. For the desired $p_1,p_2$ set
\[
 q=(1-x^{-1})p_1+(1-y^{-1})p_2,\qquad
 (w_x,w_y)=\bigl(x^{-1}(p_1+\kappa_x^*q),\,
                  y^{-1}(p_2+\kappa_y^*q)\bigr).
\]
The left side of~\eqref{eq:fitting-cycle} becomes
\[
 -q+\big((x^{-1}-1)\kappa_x^*+(y^{-1}-1)\kappa_y^*\big)q=0
\]
by the adjoint of~\eqref{eq:fitting-mean}, since the mean is self-adjoint.
The extra pairing is $\beta(q,\kappa_x\xi+\kappa_y\eta)=0$.

Return to the full $P=N/B$ and $C=B/[B,G]$. Combine the offsets
and parameters in the direct product of the primary factors of $P$. The averaging identity gives $P=[P,D]$, hence
$P=(1-x)P+(1-y)P$. A loop can therefore set one coordinate arbitrarily
modulo $B$ within its $N$-coset. Choose two loops $S$ taking the input
to the complement coordinates modulo $B$ and two loops $T$ returning
those coordinates to the target modulo $B$. Fix their parameters.
The combined complement coordinates exist simply by combining the
prime components of the offsets. The path $S,T$ leaves two central
errors. Insert an inverse cycle on each row between $S$ and $T$, and
the corresponding forward cycles after $T$. Since $T$ transports
central translations unchanged, the two differences just computed
can be chosen independently to cancel the errors. Writing $S_i,T_i$
for the transitions on row $i$ and $L_i$ for its cycle, the order is
\begin{equation}\label{eq:cycle-order}
       S_1,S_2,\quad L_1^{-1},L_2^{-1},\quad T_1,T_2,\quad L_1,L_2 .
\end{equation}
Here we reverse actual operations. Simply negating the parameters
can leave a central error. These eight loops reach the target modulo
$[B,G]$.

We finish in the original group. Set $N_i=\gamma_i(N)$.
For any generating pair $t,o$, each
element of $[B,G]$ can be realized as the left change of $t$ in
\begin{equation}\label{eq:fitting-tail}
                t\longmapsto\cc{k}{([g,o^{-1}]t)},\qquad g,k\in B .
\end{equation}
First solve modulo $N_3=\gamma_3(N)$, using the images of $1-o^{-1}$
and $1-t$ on $B/N_3$. At stage $i\ge3$ the section
$M=N_{i-1}/N_{i+1}$ is abelian, and $B$ acts trivially on it since
$[N_2,N_{i-1}]\le N_{i+1}$. Left increments of $g,k$ in $N_{i-1}$
therefore change the output modulo $N_{i+1}$ by the sum of these two
operators on $M$, since $[g,o^{-1}]$ lies in $B$ and the partial
output acts as $t$ there. Their images span $[M,G]$, which contains
$N_i/N_{i+1}$ since $N_i=[N_{i-1},N]$. Choosing increments for the
remaining error in this smaller layer preserves the preceding accuracy.
The individual increments may have nonzero terms one layer earlier
which cancel in the sum.

After each of the last two forward cycles the pair generates, as it
agrees with $(x,y)$ modulo $B$. Modulo $[B,G]$ only the row just
cycled is guaranteed correct at the first of these instants.
In fact any subgroup $J$ with $JB=G$
has $(J\cap N)N'=N$, which gives $J\cap N=N$ by nilpotence
(successively substitute modulo each $N_i$). Apply~\eqref{eq:fitting-tail}
to the just changed row immediately after its cycle. With $o$ fixed, a
cycle output $t=[v,o]\cc{u}{t_0}$ absorbs that correction at no extra
product cost, because
\begin{equation}\label{eq:absorb}
           [g,o^{-1}][v,o]=(\cc{g}{o^{-1}})(\cc{ov}{o}).
\end{equation}
These are two signed conjugates of the donor, and the outer conjugation
by $k$ is free. Use the corrected first row as the actual donor for the
second cycle. Its planned output is unchanged modulo $[B,G]$, so its
own correction can now be determined and absorbed. The total remains
sixteen.
\end{proof}

\begin{proof}[Proof of the height bound in Theorem~\ref{thm:fitting-cost}]
The Fitting height is the least length of a normal series with nilpotent
factors. Let $U_1=\ncl{a}$ and $U_{j+1}=\gamma_\infty(U_j)$, the stable
term of the lower central series. These are normal in $G$.
Assume $h\ge1$. For a height series $G=G_0\ge\cdots\ge G_h=1$,
$U_j\le G_{j-1}$ implies $U_{j+1}\le G_j$, since
$U_j/(U_j\cap G_j)$ is nilpotent. Thus $U_{h+1}=1$.
Modulo $U_2$ the four-product result applies. At each further step work
modulo $U_{j+1}$, with $N=U_j/U_{j+1}$ and $V=U_{j-1}/U_{j+1}$,
$2\le j\le h$. Stationarity gives $[N,V]=N$, and $V/N$ is nilpotent. Its Hall $p'$-subgroup
$K_p$ is characteristic there and normal in $G/U_j$.
On $P_p$ the coinvariants under $V/N$ vanish. Averaging over $K_p$
identifies its coinvariants with its fixed submodule. If this submodule
were nonzero it would have nonzero coinvariants under the remaining
$p$-group. Indeed its nonzero reduction modulo $p$ has a nonzero
invariant functional by counting orbits on the dual. This contradicts
the vanishing just proved. Lemma~\ref{lem:fitting-step} now applies
at most $h-1$ times. At every stage the chosen conjugators lift through
the quotient and the path evaluates to the prescribed residue.
For height zero the target group is trivial.
\end{proof}

\subsection*{A marked example}
\begin{example}[Six products can be necessary]\label{ex:fitting-six}
Work over $\mathbb F_3$. Let $H$ consist of triples $(v,z,M)$ with
$v$ a column of length two, $z$ a scalar and $M\in\SL_2(\mathbb F_3)$,
with multiplication
\begin{equation}\label{eq:marked-law}
 (v,z,M)(w,t,L)=(v+Mw,z+t+2\det(v,Mw),ML).
\end{equation}
This is a Heisenberg group extended by the determinant-one action.
Put $G=H\times C_2^2$ and append the two standard vectors of $C_2^2$
in order to both the target $(a,b)$ and source $(r,s)$ displayed in $H$.
In particular the second source entry is nonidentity in $G$.
\begin{equation}\label{eq:marked-rows}
 \begin{aligned}
 a&=(0,0,\mat{0}{1}{2}{1}),&
 b&=((0,1)^{\mathsf T},0,\mat{0}{1}{2}{0}),\\
 r&=(0,2,\mat{2}{2}{1}{0}),& s&=1 .
 \end{aligned}
\end{equation}

We first verify generation, the height and the residues. Write $J,L$ for
the matrices of $b,a$ and $P$ for the Heisenberg kernel. The matrices
$J^{-1}L$ and its $J$-conjugate are opposite triangular elementary
generators of $D=\SL_2(\mathbb F_3)$, which has $24$ elements. The six traceless
matrices in $D$ together with $\pm I$ form a quaternion subgroup $Q$.
Indeed $J$ and $\mat{1}{1}{1}{2}$ anticommute and square to $-I$.
The quotient by $Q$ has order three, and $L$ permutes the three
nonzero classes of $Q/\{\pm I\}$ cyclically by conjugation.
Thus $D'=[Q,D]=Q$.

In $H$, $b^2a^{-3}\in P$ has vector $(1,1)^{\mathsf T}$.
The images of its conjugates under words in $a,b$ span the vector quotient, and commutators give the
whole scalar centre by the determinant pairing. Hence $a,b$ generate
$H$. Also $[P,Q]=P$ since $-I$ acts by negation on this vector quotient and commutators of the resulting lifts give the centre.
It follows that $H'=P\rtimes Q=[H',H]$, and the successive nilpotent
residuals have orders $216,27,1$. Indeed $H'/P$ is nilpotent and $[P,H']=P$. The matrices of $ra^{-1}$ and $b$
are traceless, so the rows agree modulo $H'$. The subgroup generated by
the marked targets contains $H'\times 0$ by taking commutators. It
surjects onto $C_3\times C_2^2$ modulo this subgroup by coprimality.
This proves generation and gives height three for $G$, of order $648\cdot 4=2592$.
The marked source generates only a subgroup of order $12$, since
$r$ in $H$ has order three and the marks are independent.

Put $T_{u,\epsilon}=I+\epsilon u\det(u,-)$ for $u\ne0$ and
$\epsilon=\pm1$. As $\lambda$ ranges over $\mathbb F_3$ and $u,\epsilon$ vary, the signed conjugacy class $E$ of $r$ in $H$ is
\begin{equation}\label{eq:marked-class}
 E=\{(\lambda u,\epsilon(1-\lambda^2),T_{u,\epsilon})\}.
\end{equation}
Indeed $r$ has $u=(1,1)^{\mathsf T}$ and $\epsilon=-1$.
Conjugation by $(t,0,I)$ takes $(0,z,S)$ to
$(v,z+2\det(t,v),S)$ with $v=(I-S)t$. When $I-S$ is invertible,
call $z$ the centred scalar of that element. For $S=T_{u,\epsilon}$
the vector is $\lambda u$ with $\lambda=-\epsilon\det(u,t)$.
The displayed formula for $E$ follows since $D$ is transitive on nonzero
vectors and inversion changes the sign for vector zero.

For two factors of $E$ with independent directions we may use the
standard basis as directions, changing signs of vectors if needed.
One translation kills both vector entries by solving the two
independent determinant equations. The product then has scalar
$\epsilon+\delta$ for signs $\epsilon,\delta$ and matrix
\[
 T_{e_1,\epsilon}T_{e_2,\delta}
  =\mat{1-\epsilon\delta}{\epsilon}{-\delta}{1}.
\]
Thus products of trace zero have centred scalar zero. For equal signs
$\epsilon=\delta$ the matrix is $-T_{w,-\epsilon}$ with
$w=(1,-\epsilon)^{\mathsf T}$ and the centred scalar is $2\epsilon$.
The sign in a transvection is intrinsic, since nonzero squares are one.
Parallel directions give matrix $I$ or $T_{u,\pm1}$ and vector parallel
to $u$. In particular $-I$ never occurs. For matrix $T_{u,1}$ and
vector zero, both signs must be negative and the vector coefficients
opposite, giving scalar $-2(1-\lambda^2)\in\{0,1\}$.

Now $b\notin E^2$ since its matrix has trace zero and its centred
scalar is $2$ (take $t=(2,2)^{\mathsf T}$). Also $a\notin E$ by trace.
To exclude $a\in E^3$ it suffices to show $Ea\cap E^2=\varnothing$.
Write $L=-T_{v,-1}$ with $v=(1,-1)^{\mathsf T}$. In a product
$(\lambda u,\epsilon(1-\lambda^2),T_{u,\epsilon})a$ consider two cases.
\begin{itemize}
\item For parallel directions set $u=v$. The positive sign gives
$-I$. The negative sign gives $-T_{v,1}$ with centred scalar
$-(1-\lambda^2)$, since the translation can be taken parallel to $v$.
Membership in $E^2$ would require scalar $-2=1$.
\item Otherwise take $u=e_1,v=e_2$ in determinant-one coordinates.
The positive sign gives trace zero with centred scalar $1+\lambda^2$
(the translating vector has second coordinate $\lambda$).
The negative sign gives matrix $T_{(1,1)^{\mathsf T},1}$.
Parallelism of the output vector with $(1,1)^{\mathsf T}$ would force
$\lambda=0$, leaving scalar $-1$.
\end{itemize}
All possibilities contradict membership in $E^2$.
Every $E^j$ is closed under inversion and conjugation, with $E^0=\{1\}$.
Starting from exponents $(1,0)$ for membership in these sets, each
product adds the donor exponent to the recipient exponent.
Both positions must receive a product, since $a\notin E$ and $b\ne1$.
On the last two coordinates
the recipient matrices $A,B$ are the two distinct elementary
transvections over $\mathbb F_2$. A word of length at most five using
both and returning to the identity is one of
$AABB,ABBA,BAAB,BBAA$ (cancel adjacent repeats and use the order
three of $AB$). Starting at $(r,1)$ in $H$, the exponent pairs in that order are
$(1,2),(3,2),(3,4),(5,2)$. Each conflicts with at least one of
$a\notin E\cup E^3$ and $b\notin E^2$. Thus at least six products
are required.

For the reverse inequality keep $J,L$ as above and set $U=\mat{0}{1}{2}{2}$.
Use recipients $A,B,A,A,B,A$, with respective donor signs
$+,+,-,+,-,+$ and conjugators in $H$
\begin{equation}\label{eq:marked-tape}
            (0,0,J),\ (0,0,J),\ (0,0,L),\ b,\ (0,0,U),\ (0,0,J).
\end{equation}
That is, multiply the current recipient on the right by the signed
donor conjugated by the indicated element. The first product changes
only a mark. Writing $1,2,3$ for the first mark, the second and their
sum, the mark pairs after these products are
$(3,2),(3,1),(2,1),(3,1),(3,2),(1,2)$. The resulting $H$-coordinates
by~\eqref{eq:marked-law} are
\[
 \left(((0,2)^{\mathsf T},0,\mat{2}{0}{2}{2}),\
       ((1,0)^{\mathsf T},2,J)\right).
\]
Finally conjugate the first row by
$((1,2)^{\mathsf T},0,\mat{0}{2}{1}{1})$ and conjugate the inverse
of the second by $((0,2)^{\mathsf T},0,\mat{2}{1}{1}{1})$.
Substitution gives precisely the marked $(a,b)$ of~\eqref{eq:marked-rows}.
This determines one distance. The optimal bound at height three and
the existence of a bound uniform in height remain open here.
\end{example}

\begin{remark}[The unmarked calculation]\label{rem:unmarked}
The two marks in Example~\ref{ex:fitting-six} constrain the order
of recipients. In $H$ alone the displayed distance is four.
An earlier computational test on this group of order $648$ allowed
signed donors but did not allow independent free inversion of stored
rows. In that restricted graph the maximum prescribed distance was
five. For the product cost of Definition~\ref{def:conventions} the
maximum is four.

Here are reproducible details of this finite census. Form the $24$
conjugacy classes of $H$ using~\eqref{eq:marked-law}. For each pair
of classes store every class containing a product of representatives.
From a pair of classes replace either by a class in its product with
the other or its inverse. For product cost also identify each class
with its inverse, leaving $14$ signed classes. Representatives can
be chosen independently by free moves, so the resulting graph records
exactly the charged steps. In the restricted graph one omits the
identification but keeps both donor signs.

To find target types admitting a generating representative, fix one
representative of the first conjugacy class by simultaneous conjugation
and test every element of $H$ in the other position by subgroup closure.
For each generating target run breadth-first search and take the maximum
distance over classes meeting its two prescribed $H'$-cosets, in order.
Both graphs have reversible edges. Inverting a target coordinate
inverts the corresponding coset, which gives the same eligible signed
classes. The restricted calculation gives $76,156,12$ target types
with maxima $3,4,5$ respectively. With free inversions, $37$ of the
$68$ signed types have maximum three and $31$ have maximum four.
This census is independent of the algebraic lower certificate above.
\end{remark}

\subsection*{A separate comparison for simple groups}
The residue condition alone imposes no restriction in a perfect group.

\begin{proposition}\label{prop:simple-area}
Let $G=\langle a,b\rangle$ be finite nonabelian simple. Suppose that
\emph{each} of $a,b$ can be expressed as a product of at most $A$
conjugates of $r^{\pm1},s^{\pm1}$, with $A\ge1$ an integer. Then
$d_{\mathrm{prod}}^G((r,s),(a,b))\le C(A+1)$ for an absolute $C$.
\end{proposition}

\begin{proof}
The two target centralizers intersect in the trivial centre, so the
product of their orders is at most $|G|$. Consequently one target $z$
has conjugacy class of size at least $|G|^{1/2}$. Conjugate its fixed
expression. If the larger source class has size $M$, there are at most
$M^A$ resulting products, so $M\ge |G|^{1/(2A)}$.

Use the covering theorem of Liebeck and Shalev~\cite{LS2001} in
the form of \cite[Proposition~1.23, p.~10]{NS2012}. For a conjugacy
class $Y$ with $|Y|^k\ge |G|$, every element of $G$ is a product of
at most $ck$ members of $Y$, for an absolute $c$. Keep the larger
source as donor and apply this with $k=2A$ to the multiplier taking
the other entry to $z$. With $z$ as donor the same argument costs
at most $2c$ products per reset. If $z$ is in its prescribed position
set the other row to its target. Otherwise first set the other row to
$z$ and then set the original copy to the remaining target. This
uses at most $2cA+4c$ products.
\end{proof}

A fixed normally generating pair in $F_2$ supplies fixed expressions
for the two basis elements and hence one such $A$ in all these
quotients. Unimodularity does not do so, by
Proposition~\ref{prop:a5-example}. Even normal generation in each
finite group, without area control, gives no uniform price over
varying inputs. For odd $n\ge5$ take $a=(1\,2\,3)$,
$b=(1\,2\,\ldots\,n)$ in $A_n$. These generate since conjugation by
$b$ gives consecutive triples. The first two such triples generate
$A_4$ by transitivity and a point stabilizer of order at least three,
and $A_j$ is doubly transitive for $j\ge4$, so adjoining the next
triple gives all triples involving the new letter. The source $(a,1)$
normally generates, but the largest support can at most double per
product, giving cost at least $\log_2(n/3)$. In cyclic simple groups
\eqref{eq:prescribed} already gives equality of the pairs.

\section{Verification and reproducibility}\label{sec:verification}

The first three checks use free reduction, integral matrices and
truncated noncommutative series. The last checks concern the group
laws and moves of Section~\ref{sec:fittings}. The proofs of the bounds
use the displayed arguments. The unmarked census in
Remark~\ref{rem:unmarked} is a finite computation.
\begin{enumerate}
\item \emph{Literal word witness and forward reductions.} Constructing $(r,s)\in F_2^2$ by inverting~\eqref{eq:ten-tape} at $(g_1,g_2,g_3,g_4)=(yc^{17},c^{11},c^{18},c^{-6})$ produces reduced words of lengths $|r|=279$ and $|s|=93$. Replaying the ten forward ordinary moves of~\eqref{eq:ten-tape} and the six compiled general moves of Proposition~\ref{prop:free-witness}(2) in $F_2$ both recover $(x,y)$ identically, degree-three Magnus expansion confirms $\pi_4(r,s)=X[-T]$ with $T=\mat{23}{6}{6}{17}$, and flipping the sign of any of the four conjugators breaks the class-three endpoint. Reducing $w=[[[s,x],x],x]$ yields a cyclically reduced conjugate $v$ of length $\ell=752$ with $v^{-1}$ absent from $v^2$, trivial degree-three Magnus truncation, and nontrivial degree-four Magnus truncation.
\item \emph{Direct enumeration.} Multiply the elementary matrices on the left, retaining identity products that use both recipients. There are $16$ signed slide words of length at most five and $12$ six-letter bare words with four positive products and two inversions. For each bare word take three distinct slots from its seven gaps and two rows. Repeated slots would merge and are excluded by Lemma~\ref{lem:cyclic-cut}. For each triple solve~\eqref{eq:projector-sum} modulo scalar matrices, then use~\eqref{eq:heisenberg-law} to test~\eqref{eq:donor-product}. Of $4368$ triples, $3216$ fail the span test, $576$ give a wrong constant and $576$ give a quadratic without an integral root. The common local path of Remark~\ref{rem:local-global} can be checked on the literal witness by substituting $t=137$ modulo $8\cdot27$ through degree three.
\item \emph{Lifting.} At each stage compare the corrected endpoint with the basis, and compare the parameters with the preceding parameters one degree lower. Tests on selected normalized presentations, including the pair of Proposition~\ref{prop:a5-example}, give finite checks only.
\item \emph{Soluble sections.} In a mixed-prime kernel of order
$1944$, $150$ trials of~\eqref{eq:cycle-order} with the final
corrections in~\eqref{eq:absorb} reached both targets. For a separate
action over $\Z/9$, negating parameters in place of reversing the
cycle failed on $60$ of $81$ cycles. In a class-four kernel over
$\mathbb F_5$ the two parameters together reached all $3125$ tail
elements on each row, whereas either alone reached $625$. These
tests concern particular actions only.
\item \emph{Signed classes and marks.} Multiplication of triples
and, separately, multiplication of the block matrices
\[
 \begin{pmatrix}
  1&2\det(v,M{-})&z\\
  0&M&v\\
  0&0&1
 \end{pmatrix}
\]
in~\eqref{eq:marked-law} give $|E|=24$, $|E^2|=199$, $|E^3|=576$
for~\eqref{eq:marked-class}. The algebraic cases were checked on all
$576$ ordered products and all $24$ members of $Ea$. With the two
marks tracked by addition modulo two, the search of
Remark~\ref{rem:unmarked} gives distance six in both directions.
Flipping any one donor sign after the first step
of~\eqref{eq:marked-tape} breaks the endpoint. At the first step
the donor has order two and the sign is immaterial.
\end{enumerate}

\subsection*{Scope of formal verification and data availability}
Separate Lean~4 checks concern a scaled coordinate group, a parametrization of conjugation there, two conditional arithmetic exclusions, a two-factor direction calculation and a four-factor example. They do not identify that model with $N_4$, prove either main
theorem or cover Section~\ref{sec:fittings}. A separate mutation
test of the original auxiliary examples missed an inverse-coordinate
sign change; an augmented check adding a left-inverse test on the
product detected both tested changes on the recorded toolchains,
though these auxiliary records concern only scaled coordinate
calculations. Other formal work on qualitative reachability, normal-closure multiplication and nilpotent generation does not count the directed moves used here. The printed formulas specify the finite examples and census.
The supporting scripts also include tests on additional inputs. Verification programs, run records and a formalization inventory are retained in the project records. No public code deposit or complete machine verification is claimed.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}